\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\itshape}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\normalfont}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{defopen}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}

\newcommand{\WW}{\mathbb W}
\newcommand{\OO}{\mathcal O}
\newcommand{\Qb}{\overline{\mathbf Q}}
\newcommand{\Fb}{\overline{\mathbf F}}
\newcommand{\Zhat}{\widehat{\mathbf Z}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cE}{\mathcal E}

\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cU}{\mathcal U}
\newcommand{\cX}{\mathcal X}
\newcommand{\fS}{\mathfrak S}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GSpec}{\operatorname{GSpec}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\LC}{\operatorname{LC}}
\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\FLC}{\operatorname{FLC}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\Weil}{\mathrm{Weil}}
\newcommand{\id}{\mathrm{id}}

\begin{document}

\title[Obstructions to a Drinfeld Lemma over the Integers]{Obstructions to a Drinfeld Lemma over the Integers:\\
Finite Covers, Commuting Frobenius Comparisons,\\
and Cyclotomic Descent}

\author{Lucas Duchet-Annez}
\thanks{ORCID: \texttt{0009-0000-3038-308X}}
\date{December 2026}

\begin{abstract}
We study a finite-cover version of a two-leg Drinfeld-lemma problem over $S = \Spec \Z[1/23]$. On a specified category of integer-flat rings with Frobenius lifts and a varying principal Cartier ideal, we prove a one-leg recognition theorem recovering the full finite \'etale category $\Fin(\Pi)$ ($\Pi = \pi_1^{\et}(S)$) from the diagram of single-orbit observations, under either one simultaneous lift ($\Lambda = \Z$) or commuting prime-indexed lift automorphisms ($\Lambda = \bigoplus_{p \ne 23} \Z e_p$).

Everything beyond this one-leg recognition is an obstruction or a reformulation of the remaining two-leg problem. For two legs over a single common base, ordinary partial descent yields $\Fin(\Pi \times \Zhat)$ and admits an unwanted three-sheet $C_3$-torsor. If both projected regular torsors for a nonabelian finite quotient $Q$ survive as descent objects but coincide before descent, commuting comparisons preserving their component partitions cannot produce joint surjectivity onto $Q^2$; conversely, imposing the arithmetic first return directly on the cubic sheets over the common base excludes a required object. A stationary-return argument shows that a single shift generator must already see the full arithmetic image $\Pi^2$ before descent, whereas prime-indexed shifts leave the minimal pre-descent image $H_{\min} = \Pi \times_{C_{\cyc}} \Pi$ ($C_{\cyc} = \Z_{23}^\times$) and force a finite reciprocity congruence test on relative characters. We evaluate five candidate geometries (big Witt ghosts and $[\WW/\WW^\times]$, the $23$-power cyclotomic tower, the Habiro ring, and two untilts at distinct primes), distinguish a formal continuous cyclotomic descent model (via a full proof of $\pi_1(\cA \boxtimes \cB) \simeq \pi_1(\cA) \times \pi_1(\cB)$ for connected pointed coherent topoi) from the affine tensor product $R_\infty \otimes_R R_\infty \simeq \LC(C_{\cyc}, R_\infty)$, and formulate the residual geometric K\"unneth problem and its equivalence with slice base change. In Appendix~\ref{app:gelfand}, we establish an obstruction to realizing $\Fin(H_{\min})$ or $\Fin(\Pi^2)$ as the absolute finite-cover category of a fixed-prime Gelfand stack over $\Q_r$ admitting a finite-degree point.

We make no claim of a two-leg construction, a Drinfeld lemma over $\Z$, or progress on unrestricted rank-two shtukas beyond the stated results.
\end{abstract}

\maketitle

\clearpage
\setcounter{tocdepth}{2}
{\small\linespread{1.05}\selectfont\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction, Scope, Prior Series Overlap, and Verification Status}
\label{sec:intro}

\secguide{This section states the two-leg finite-cover problem over $S = \Spec \Z[1/23]$, situates it in the literature and relative to our earlier papers, summarizes the positive one-leg theorem and the two-leg obstructions, and records the exact verification status.}

\subsection{The problem, background, and main results}

Write $R = \Z[1/23]$, $S = \Spec R$, choose a geometric generic point $\bar\eta$ of $S$, and set $\Pi = \pi_1^{\et}(S, \bar\eta)$. We use arithmetic Frobenius throughout. Write $\Fin(G)$ for the category of finite sets with continuous action of a profinite group $G$, and $\FLC(\cE)$ for the category of finite locally constant sheaves on a topos $\cE$, always including all morphisms. A \emph{leg} is a geometric morphism to the small \'etale topos $S_{\et}$, or its induced pullback functor on finite covers when working purely in Galois categories.

The two-leg finite-cover problem asks whether a connected geometry with two labelled legs and commuting partial Frobenius comparisons induces an equivalence with $\Fin(\Pi^2)$ away from repetition and with $\Fin(\Pi)$ on the repeated locus, with restriction along the diagonal $\Pi \to \Pi^2$, such that the moving slot acts by the appropriate residue Frobenius at stationary points while the spectator remains fixed. Crucially, an answer must explain both the independence of the two legs and the absence of unwanted extra finite systems; forming a product of topoi over sets inserts the commuting factor actions at the outset rather than deriving them geometrically.

\paragraph{\emph{Background.}}
Over a finite field, Drinfeld's lemma recovers the product of independent fundamental groups via partial Frobenius descent; see Drinfeld~\cite[Theorem~2.1]{Dri87}, Kedlaya's Arizona Winter School notes~\cite[\S 4.2]{Ked19}, and Scholze--Weinstein~\cite[Lecture~16]{SW20}. For the role of partial Frobenius in global function-field Langlands parametrization, see V.~Lafforgue~\cite{Laf18}; for the $p$-adic local analogue and simple connectivity of Fargues--Fontaine curves, see~\cite[Lecture~16]{SW20} and Kedlaya~\cite[\S\S 9--10]{Ked21}. On rings with commuting Frobenius lifts ($\Lambda_{\cP}$-rings and binomial rings), we use the perspective of Wilkerson~\cite{Wil82} and Borger~\cite{Bor11}, and on distinguished generators in Witt rings the criterion of Bhatt--Scholze~\cite[Lemmas~2.24--2.25, Theorem~3.10]{BS22}. For topological realizations of absolute Galois groups in characteristic zero, see Kucharczyk--Scholze~\cite{KS18}; for the global Weil-group and analytic-stack context over $\Spec \Z$, see Clausen~\cite{Cla26}, Scholze~\cite{Sch26}, and Ansch\"utz--Bosco--Le~Bras--Rodr\'iguez~Camargo--Scholze~\cite{ABLBRCS25}.

\paragraph{\emph{Summary of results (narrow scope).}}
The sole positive geometric recognition theorem in this paper is Theorem~\ref{thm:one-leg} of Section~\ref{sec:one-leg}: on a specified diagram $Y_1$ of integer-flat rings with Frobenius lifts and a varying principal Cartier ideal, the diagram of single-orbit observations recovers $\Fin(\Pi) \simeq \FLC(Y_1)$, under either one simultaneous lift or commuting prime-indexed lift automorphisms. Everything else in the paper is an obstruction or a reformulation:
\begin{itemize}
\item \emph{Elementary common-base and descent obstructions (Sections~\ref{sec:common-base}--\ref{sec:normalizer}):} Over a single common base, ordinary partial descent yields $\Fin(\Pi \times \Zhat)$ and admits an unwanted $C_3$-torsor (Section~\ref{sec:c3-obstruction}); if two projected regular $Q$-torsors for a nonabelian quotient $Q$ coincide before descent, the elementary normalizer identity $\Aut_G(H \backslash G) = N_G(H)/H$ rules out joint surjectivity onto $Q^2$ (Section~\ref{sec:normalizer}).
\item \emph{Stationary-return bounds and finite reciprocity (Sections~\ref{sec:stationary}--\ref{sec:reciprocity}):} A single shift generator per slot with stationary returns covering $Q^{\ab}$ forces full pre-descent image $H = G$ (Proposition~\ref{thm:single-move}); prime-indexed shifts leave the minimal pre-descent image $H_{\min} = \Pi \times_{C_{\cyc}} \Pi$ ($C_{\cyc} = \Z_{23}^\times$) and force a continuity/reciprocity test on relative displacement characters that rules out discrete prime-indexed descent (Section~\ref{sec:reciprocity}).
\item \emph{Five geometric tests (Section~\ref{sec:five-tests}):} Explicit computations for the two-ghost Witt ring $D_{12} = R \times_{\F_2} R$ and the quotient stack $[\WW/\WW^\times]$, the $23$-power cyclotomic tower $R_\infty = R[\mu_{23^\infty}]$, the Habiro completion $\cH[1/23]$, and two untilts at distinct primes.
\item \emph{Formal cyclotomic model and geometric K\"unneth reformulation (Sections~\ref{sec:formal-model}--\ref{sec:kunneth}):} A full proof of $\pi_1(\cA \boxtimes \cB) \simeq \pi_1(\cA) \times \pi_1(\cB)$ for connected pointed coherent topoi (Lemma~\ref{lem:product-pi1}), contrasting continuous deck descent on $\cE_\infty \boxtimes \cE_\infty$ with the affine tensor product $R_\infty \otimes_R R_\infty \simeq \LC(C_{\cyc}, R_\infty)$, and the exact-sequence equivalence between two-leg recognition, finite-cover K\"unneth over the cyclotomic tower, and slice base change (Proposition~\ref{prop:kunneth-equiv}).
\item \emph{Fixed-prime Gelfand-stack obstruction (Appendix~\ref{app:gelfand}):} No fixed-prime Gelfand stack over $\Q_r$ admitting a finite-degree point $\GSpec(K) \to X$ can have absolute finite locally constant category equivalent to $\Fin(H_{\min})$ or $\Fin(\Pi^2)$ (Proposition~\ref{prop:gelfand-obstruction}), alongside a separate scalar-leg obstruction and a real-norm continuity test.
\end{itemize}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,194)(0,0)
  \put(0,0){\includegraphics{figures/fig1_obstruction_map.pdf}}
  \put(63,168){\makebox(0,0){\scriptsize\bfseries Positive (\S\ref{sec:one-leg})}}
  \put(63,139){\makebox(0,0){\scriptsize One-leg diagram $Y_1$}}
  \put(63,124){\makebox(0,0){\scriptsize $\Lambda = \Z$ or $\bigoplus \Z e_p$}}
  \put(63,108){\makebox(0,0){\scriptsize single-orbit cuts $E_A$}}
  \put(63,92){\makebox(0,0){\scriptsize $\Fin(\Pi) \simeq \FLC(Y_1)$}}
  \put(63,66){\makebox(0,0){\tiny\itshape No lift on covers;}}
  \put(63,54){\makebox(0,0){\tiny\itshape single orbit only;}}
  \put(63,42){\makebox(0,0){\tiny\itshape no 2-leg space built}}
  \put(208,170){\makebox(0,0){\scriptsize\bfseries Common-Base Obstructions}}
  \put(208,148){\makebox(0,0){\scriptsize \S\ref{sec:common-base}--\ref{sec:c3-obstruction}: $\Fin(\Pi\times\Zhat)$ \& $C_3$}}
  \put(208,133){\makebox(0,0){\scriptsize \S\ref{sec:normalizer}: $\Aut_G(H\backslash G)=N_G(H)/H$}}
  \put(208,118){\makebox(0,0){\tiny $S_3$ witness ($t^3-t-1$, disc $-23$)}}
  \put(208,86){\makebox(0,0){\scriptsize\bfseries Stationary \& 5 Tests (\S\ref{sec:stationary}--\ref{sec:five-tests})}}
  \put(208,64){\makebox(0,0){\scriptsize single move $\implies H = G$}}
  \put(208,49){\makebox(0,0){\scriptsize prime moves $\implies H_{\min}=\Pi\times_C\Pi$}}
  \put(208,34){\makebox(0,0){\tiny Witt, cyclotomic, Habiro, untilts}}
  \put(355,170){\makebox(0,0){\scriptsize\bfseries Fixed-Prime Gelfand}}
  \put(355,148){\makebox(0,0){\scriptsize Appendix~\ref{app:gelfand}: $\GSpec(K)\to X$}}
  \put(355,133){\makebox(0,0){\scriptsize unram.\ $\Z/3^j$-torsor over $\Q_r$}}
  \put(355,118){\makebox(0,0){\tiny rules out absolute $\Fin(H_{\min}), \Fin(\Pi^2)$}}
  \put(355,86){\makebox(0,0){\scriptsize\bfseries Residual Problem (\S\ref{sec:formal-model}--\ref{sec:kunneth})}}
  \put(355,64){\makebox(0,0){\scriptsize formal $\cE_\infty \boxtimes \cE_\infty \ne R_\infty \otimes R_\infty$}}
  \put(355,49){\makebox(0,0){\scriptsize Prop.~\ref{prop:kunneth-equiv}: K\"unneth $\iff$ (PBC)}}
  \put(355,34){\makebox(0,0){\tiny two geometric legs remain open}}
  \put(68,5){\makebox(0,0){\tiny\itshape Positive recognition}}
  \put(272,5){\makebox(0,0){\tiny\itshape Two-leg obstructions, tests, and K\"unneth reformulation}}
\end{picture}
\caption{Roadmap of the paper. The positive result is the single-orbit one-leg recognition theorem ($\Fin(\Pi) \simeq \FLC(Y_1)$). All subsequent sections establish obstructions to naive two-leg constructions, analyze five candidate geometries and fixed-prime Gelfand stacks, and isolate the residual geometric K\"unneth problem.}
\label{fig:obstruction-map}
\end{figure}

\subsection{Relationship to earlier series papers and related work}
\label{subsec:overlap}

This paper continues a series of preprints on absolute shtuka obstructions and relative substitutes~\cite{Duc26-05608,Duc26-06087,Duc26-10479,Duc26-11144,Duc26-11255,Duc26-12126}. Because several ingredients (such as the $S_3$ splitting field of $t^3 - t - 1$ of discriminant $-23$, or the vanishing $\Hom(\Pi, C_3) = 0$) recur across the series in different roles, we record the exact boundary between what refines earlier papers and what is new here:

\begin{itemize}
\item \emph{One-leg recognition:} Earlier papers established finite-cover recognition on ringed-topos position substitutes~\cite{Duc26-05608,Duc26-10479} and refined it via primitive witness descent on coherent small-germ observation topoi for ordered rank-two planes~\cite{Duc26-11144} (used as input in~\cite{Duc26-11255,Duc26-12126}). Section~\ref{sec:one-leg} refines one-leg recognition to an intrinsic polynomial-frame diagram $Y_1$ without externally marked frames, handling both one simultaneous lift ($\Lambda = \Z$) and commuting prime-indexed lifts ($\Lambda = \bigoplus_{p \ne 23} \Z e_p$), with explicit coherent syntactic observation topoi $E_A$ for arbitrary periods and finite-stage/root-cover map descent.
\item \emph{Single-prime gluing vs.\ partial-descent obstructions:} In~\cite{Duc26-06087}, we proved that gluing local single-prime blocks $(H_p \times H_q)$ to three global vertices $(1, 2, \Delta)$ up to isomorphism cannot produce $\Fin(\Pi^2)$, using the $S_3$ cover of $X^3 - X - 1$ (and showed that rigidifying edge paths depends on exhaustiveness). Neither~\cite{Duc26-06087} nor any of~\cite{Duc26-05608,Duc26-10479,Duc26-11144,Duc26-11255,Duc26-12126} contains the partial-descent $C_3$-torsor obstruction on relative displacements $a - b \bmod 3$ (Section~\ref{sec:c3-obstruction}), the common-torsor normalizer obstruction $\Aut_G(H \backslash G) = N_G(H)/H$ (Section~\ref{sec:normalizer}), the stationary-return pre-descent bounds ($H = G$ for a single shift; $H_{\min} = \Pi \times_{C_{\cyc}} \Pi$ for prime-indexed shifts) and finite reciprocity test (Sections~\ref{sec:stationary}--\ref{sec:reciprocity}), the five-geometry test suite (Section~\ref{sec:five-tests}), the coherent-topos product lemma and cyclotomic K\"unneth reformulation (Sections~\ref{sec:formal-model}--\ref{sec:kunneth}), or the fixed-prime Gelfand-stack obstruction (Appendix~\ref{app:gelfand}).
\item \emph{Distinct uses of $\Hom(\Pi, C_3) = 0$:} In~\cite{Duc26-12126}, $\Hom(\Pi, C_3) = 0$ is used to obstruct a continuous $\Pi$-action on a bare fixed compact fibre ($z^3 + z^2 - 2z - 1 = 0$ at $p = 2$), and $x^2 - x + 6$ is used to show that the frame tower is only a pseudo-torsor on the equivariant \'etale site over $S$. Here, $\Hom(\Pi, C_3) = 0$ plays a separate role in Section~\ref{sec:c3-obstruction} (unwanted $C_3$-torsors under ordinary partial descent) and in Appendix~\ref{app:gelfand} (ruling out $\Z/3^j$-quotients of $H_{\min}$ and $\Pi^2$).
\item \emph{Related Hexagon preprints:} Alderliefste~\cite{Ald26} shows that requiring rational Frobenius lifts to extend across a finite Galois cover at a positive density of primes forces Frobenius to be central in the Galois group; this directly explains why our one-leg site in Section~\ref{sec:one-leg} uses the \'etale sites of cuts $A/I$ with \emph{no} Frobenius lift imposed on finite covers. Le~Blanc~\cite{LeB26} studies simultaneous power comparisons on $\Z[\mu_\infty]$ with abelian ($\Zhat^\times$) action; this aligns with our cyclotomic-tower test in Section~\ref{subsec:cyclotomic-habiro}, where deck actions alone remain abelian and cannot supply two independent $A_3$ directions.
\end{itemize}

\subsection{Verification status and epistemic boundaries}
\label{subsec:verification}

Following the verification-status convention of~\cite{Duc26-12126}, we record the exact review state of each part of this manuscript:
\begin{enumerate}
\item \emph{Sections~\ref{sec:stationary}--\ref{sec:kunneth} and Appendix~\ref{app:gelfand}} underwent an independent fresh-context AI referee pass and were revised to incorporate all findings (including the full proof of Lemma~\ref{lem:product-pi1}, the exact abelianization coset condition in Proposition~\ref{thm:single-move}, the $!$-ability justification in Proposition~\ref{prop:gelfand-obstruction}, and all citation corrections).
\item \emph{Sections~\ref{sec:one-leg}--\ref{sec:normalizer}} received an independent fresh-context AI referee pass; their Revision~1 updates have \emph{not} been re-refereed.
\item \emph{Sanity scripts:} A standalone Python script (\texttt{check\_rank\_two\_prime\_lifts.py}) verifies the finite numerical examples of Sections~\ref{sec:normalizer}--\ref{sec:five-tests} (the cubic $t^3 - t - 1$ at $2$ and $5$, the stationary corrections, the order-$18$ equal-sign subgroup of $S_3^2$, the Witt-seam gluing permutation, the first $20$ cyclotomic congruence levels $2^{22 \cdot 23^{n-1}} \equiv 1 \pmod{23^n}$, and the component criterion across all $59$ two-generated subgroups of $S_3^2$). These finite checks are sanity checks only; they do not verify descent, normality, or any infinite-tower theorem.
\item \emph{No external human refereeing or formal proof assistant mechanization} has been carried out for the theorems of this paper.
\end{enumerate}

\section{Recognition on a Single Orbit of Cuts}
\label{sec:one-leg}

\secguide{We define the simultaneous and prime-indexed lift test categories, construct the coherent syntactic observation topoi $E_A$ and diagram topos $Y_1$, prove the perfection, separation, and normality lemma on the free cut, handle generic descent and inertia (including the two dyadic towers at $2$), establish finite-stage and primitive-root map descent, and prove Theorem~\ref{thm:one-leg}.}

\subsection{Tests, lift conventions, and the observation site}
\label{subsec:tests-site}

Fix throughout a diagram one of the following two lift conventions over $R = \Z[1/23]$:
\begin{itemize}
\item \emph{Simultaneous convention:} $\Lambda = \Z$ and $e_p = 1$ for every retained prime $p \ne 23$. A single automorphism $s = \psi_1$ lifts every retained Frobenius.
\item \emph{Prime-indexed convention:} $\Lambda = \bigoplus_{p \ne 23} \Z e_p$, where the $\psi_{e_p}$ are commuting automorphisms lifting their respective Frobenii.
\end{itemize}
Write $\psi_g$ for the action of $g \in \Lambda$. All test rings $A$ are nonzero integer-flat $R$-algebras satisfying $\psi_{e_p}(x) \equiv x^p \pmod{p A}$ for every $p \ne 23$, with divided correction $\delta_p x = (\psi_{e_p} x - x^p)/p$. Because the $\psi_g$ commute and $A$ is integer-flat, every shift commutes automatically with every $\delta_p$ by cancellation of $p$. Crucially, \emph{no} Frobenius lift on finite \'etale covers is imposed (compare Alderliefste~\cite{Ald26}, where extending rational lifts across finite Galois covers forces central Frobenius images).

In the terminology of Borger~\cite[\S 1.6]{Bor11}, the underlying prime-indexed rings are torsion-free $\Lambda_{\cP}$-rings with bijective Adams operations for $\cP = \{p : p \ne 23\}$ (compare Wilkerson~\cite{Wil82}; the identity at $23$ may be adjoined since $23$ is invertible). In the simultaneous case with $s = 1$, the rings are binomial rings, as identity Adams operations at every prime yield the binomial operations $\binom{x}{n}$ in the rationalization by Newton's identities.

Require that $A_\Q$ be reduced and equal to $B[X]$, a polynomial ring over the subalgebra $B = \Q[(A_\Q)^\times]$ generated by all rational units. Put $C_0 = A \cap B$, and require the existence of an invariant $X \in A$ as above such that
\[
  \bigl(A \cap (B + B X)\bigr)^\Lambda = C_0^\Lambda \oplus C_0^\Lambda X.
\]
This is an intrinsic property of $(A, \psi)$: polynomial changes of variable in one variable over a reduced ring are affine (checked over all residue fields), so any two admissible frames differ by $X' = a X + b$ with $a \in (C_0^\Lambda)^\times$ and $b \in C_0^\Lambda$.

A \emph{position} is a proper principal Cartier ideal $I \subset A$ admitting a generator $y = \lambda X + c$ with $(\lambda, c) C_0 = C_0$, whose active set $\{p \ne 23 : I + pA \ne A\}$ has cardinality at most $1$. For some single such generator, require affine functions $h_p, k_p \in C_0 + C_0 X$ ($p \ne 23$) such that
\begin{equation}
  h_p y + k_p \delta_p y \equiv 1 \pmod{p A},
  \qquad k_p = 0 \text{ outside the active set}.
  \label{eq:witness-congruence}
\end{equation}
The frame, generator, and witness functions are not part of the marked data; any two generators differ by a unit in $C_0$. Morphisms of tests are $\Lambda$-equivariant ring maps carrying an admissible frame to an admissible frame and each marked ideal to its extension. Under a frame change $X' = a X + b$, $y' = u y$ has coefficients $u\lambda / a$ and $uc - u\lambda b/a$, making the relative section $[\lambda : -y]$ intrinsic.

\begin{definition}[Coherent syntactic observation site $E_A$]
\label{def:observation-site}
Set $B_0 = A/I$ and $L = \{h \in \Lambda : \psi_h I = I\}$, with induced automorphisms $\sigma_h \in \Aut(B_0)$. Fix a small skeleton $\cU$ of affine \'etale charts $U = \Spec D$ of finite presentation over $\Spec B_0$, with finite jointly surjective covers (including the empty cover of $\emptyset$). Write $U^h = \Spec(D \otimes_{B_0, \sigma_h} B_0)$, identifying iterated twists canonically. Let $E_A$ be the sheaf topos of the coherent syntactic site (finite contexts of variables with coherent formulas built from finite $\wedge, \vee, =, \exists$, provably functional arrows, and jointly exhaustive finite covering families) generated by:
\begin{enumerate}
\item a sort $x(U)$ for each $U \in \cU$ and operation $x(f) : x(U) \to x(V)$ for each $f : U \to V$, satisfying functoriality and flatness ($x(1)$ is a singleton and pullback cones map bijectively to fibre products of sorts);
\item for every covering family $\{U_i \to U\}$, the covering sequent asserting that every element of $x(U)$ locally lifts to some $x(U_i)$;
\item for each $h \in L$ and $U \in \cU$, a bijection $\tau_{h,U} : x(U) \to x(U^h)$ with its inverse, satisfying naturality $x(f^h) \tau_{h,U} = \tau_{h,V} x(f)$, composition $\tau_{k, U^h} \tau_{h,U} = \tau_{h+k, U}$, and $\tau_{0,U} = \id$;
\item for every pure positive period $h = m e_p \in L$ ($m > 0$), setting $V_p = \Spec(B_0/p)$, the vertical normalization $\tau_{h,U} = x(F_{U/V_p}^{(m)})$ on charts over $V_p$ (where the relative Frobenius $U \to U^h$ acts by $d \otimes b \mapsto d^{p^m} b$, an isomorphism for \'etale $U$), imposed on general charts after restriction to $V_p$.
\end{enumerate}
\end{definition}

In clause~(4), $V_p$ is clopen for the indicated period: $\psi_{m e_p} y = u y$ gives $y(u - y^{p^m-1}) \in pA$; locally above $(p, y)$ the second factor is a unit, so $y = p b$, and~\eqref{eq:witness-congruence} makes $\delta_p y$ (hence $b$, via $\delta_p(pb) \equiv b^p \pmod p$) a unit there, forcing $p = 0$ locally on $B_0$. Equivalently, one may index charts by all translates of $I$ and transport along $\Lambda$; for $L = 0$ one recovers $(\Spec B_0)_{\et}$.

\begin{remark}[A disconnected entry]
\label{rem:disconnected-entry}
Individual cuts $E_A$ need not be connected, so entrywise $\FLC$ is \emph{not} a Galois category. For example, take $A = \Q[X]$, $I = (X)$, $s = 1$; then $B_0 = \Q$ and $L = \Z$ with generator $\alpha$ acting on the point functor. The subobject $U$ where $\alpha$ fixes the two sheets of $x(\Spec \Q(i))$ and its complement $V$ where $\alpha$ swaps them are both nonempty (realized by $\id$ and complex conjugation at $\bar\eta$), giving $1 = U \amalg V$ nontrivially in $E_A$.
\end{remark}

For any test arrow $e \to e'$, chart base change gives a contraction $q : E_{e'} \to E_e$ restricting transport to the old stabilizer. Let $Y_1$ be the diagram topos over the category of \emph{rows} $r = (c \to e)$ (arrows $r \to r'$ given by $c' \to c$ and $e \to e'$ factoring $r'$) with entry $E_e$ at $r$, transition maps $q^* P_r \to P_{r'}$, and entrywise covers, finite limits, and colimits. An object $P \in \FLC(Y_1)$ is a sheaf locally isomorphic to a finite constant set on a jointly epimorphic family (cardinality allowed to vary across members). Any trivialization pulled along a row arrow forces the transition to be invertible; comparing arrows from endpoint identities yields cartesian comparisons along test arrows, and conversely cartesian families on identities reconstruct $Y_1$-sheaves.

\begin{theorem}[One-leg recognition from the diagram of single-orbit observations]
\label{thm:one-leg}
Under either the simultaneous ($\Lambda = \Z$) or the prime-indexed ($\Lambda = \bigoplus_{p \ne 23} \Z e_p$) convention, evaluation of finite \'etale covers of $S = \Spec \Z[1/23]$ on the quotient germs induces an equivalence of categories
\begin{equation}
  \Fin(\Pi) \;\xrightarrow{\,\sim\,}\; \FLC(Y_1).
  \label{eq:one-leg-equiv}
\end{equation}
\end{theorem}

The remainder of Section~\ref{sec:one-leg} proves Theorem~\ref{thm:one-leg}. We emphasize that~\eqref{eq:one-leg-equiv} is a statement about the \emph{entire diagram} $Y_1$; individual entries $E_A$ can have strictly more covers and can even be disconnected (Remark~\ref{rem:disconnected-entry}).

\subsection{Free and doubled presentations}
\label{subsec:free-presentations}

Bound activity by $P = \emptyset$ or $P = \{p\}$, and set $R_P = \Q$ or $\Z_{(p)}$ respectively. Start over $\Q$ with a $\Lambda$-invariant variable $X$, a unimodular row $(\lambda, c)$ with B\'ezout variables $l \lambda + m c = 1$, and free affine witness coefficients for $h_p, k_p$ at every $p \ne 23$ (omitting $k_p$ outside $P$). Give all scalar symbols independent $\Lambda$-translates with translated row relations. For each basic scalar family $f_g$, adjoin an independent family $z_g$ and invert $z_g$ and $z_g - f_g$ so every basic scalar is a difference of units. Writing $y = \lambda X + c$, let $D$ be the $R$-subalgebra of this rational polynomial algebra generated by all symbols, inverses, $X$, and $(h_p y + k_p \delta_p y - 1)/p$ ($p \ne 23$), closed under all $\psi_g$ and $\delta_p$. Then $D$ is integer-flat with rationalization the ambient polynomial ring in $X$.

For the doubled presentation $D_2$, include $\Lambda$-invariant $a^{\pm 1}, b$, a freely translated unit $u$, the frame change $X' = a X + b$, $y' = u y$, and independent B\'ezout, witness, and scalar-splitting variables for the second row (including a splitting for $b$). Two canonical maps $D \to D_2$ admit a common retraction setting $a = u = 1$, $b = 0$, copying choices, and setting auxiliary units for $b$ to $1$.

Both $D_\Q$ and $(D_2)_\Q$ are integral domains (unimodular rows give copies of $\mathrm{SL}_2$ up to signs; extra B\'ezout solutions are affine lines; remaining factors are affine/toric localizations), with rational $\Lambda$-invariants equal to polynomials in $X$ (and $a^{\pm 1}, b$ on $D_2$) by translating any finite index list off itself and using faithful flatness. At any fixed prime $p \ne 23$, localizing at $\Z_{(p)}$ makes all corrections $\delta_q$ ($q \ne p$) ordinary ring expressions; decomposing indices into chains indexed by $\Lambda / \Z e_p$, the only nontrivial divided operation along each chain is $\delta_p$. For any perfect $\F_p$-algebra $k$, ring maps $D/p \to k$ correspond by strict Witt lifting to maps $D \to W(k)$ equivariant for $\psi_{e_p}$ \emph{alone}: assigning one Witt vector per $e_p$-chain subject to the row and witness equations recovers all $p$-translates via Witt Frobenius $F^{\pm 1}$, while fixed parameters have digits locally constant in $\F_p$. Specializing $a \in \Z_p^\times$, $b \in \Z_p$, and $X \in \{0, 1\}$ in $W(k)$ (with generic rows avoiding zero at $X$ and splittings avoiding two residues) detects integrality of invariant affine coefficients $m X + n$ modulo every $p^j$, verifying the integral frame condition on both $D$ and $D_2$.

\subsection{Perfection, separation, and normality of the free cut}
\label{subsec:normality-cut}

Over $\Q$, $\lambda$ is invertible on $y = 0$ by the unimodular row, so eliminating $c$ and one B\'ezout variable yields smooth integral charts and shows that $D_\Q / (y)$ is a normal domain with free $\Lambda$-orbits.

\begin{lemma}[Witt digits, separation, and integrality on the free cut]
\label{lem:digits-cut}
Let $H = D$ or $D_2$. At every retained prime $p \ne 23$:
\begin{enumerate}
\item The reduction $H/p$ is perfect. On each piece obtained by fixing the first digits of the $\Lambda$-invariant parameters, $H/p \cong \LC(T, B_*)$ where $T$ is the profinite space of remaining fixed digits and $B_*$ is a perfect integral domain.
\item The reduction $x = \bar y$ is regular in $H/p$. For $H = D$ at an active prime $p \in P$, the quotient $W(B_*)/(y)$ is $p$-adically separated and complete, and every element of $(W(B_*)/(y))[1/p]$ integral over $W(B_*)/(y)$ already lies in $W(B_*)/(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\psi_{e_p}$ is bijective on $H$ and induces Frobenius modulo $p$, $H/p$ is perfect. Since $H$ is integer-flat, its $p$-adic completion is the strict $p$-ring $W(H/p)$, giving for every perfect $\F_p$-algebra $k$ a natural bijection
\[
  \Hom(H/p, k) \;\simeq\; \{f : H \to W(k) : f \psi_{e_p} = F f\}.
\]
By Section~\ref{subsec:free-presentations}, the right-hand side classifies one Witt vector per $e_p$-chain for each free symbol (with translates recovered by $F^{\pm 1}$) and Frobenius-fixed digits ($t^p = t$) for $X$ (and $a^{\pm 1}, b$ on $D_2$), subject to row identities, first-digit unit conditions, and the witness congruence modulo $p$.

Change variables from $(\lambda, c)$ to $(\lambda, y)$, from $(l, m)$ to $(l - m X, m)$, and replace each affine witness by its value and slope (with polynomial inverses at every Witt truncation). Writing $y = \sum_{i \ge 0} p^i [a_i]$ and $x = a_0$, expanding $(F y - y^p)/p$ yields $e = \overline{\delta_p y} = a_1^p$. At an active prime, the residue witness relation on each chain is $\bar h x + \bar k e = 1$ (and for $y' = u y$, $(\bar u x, \bar u^p e + x^p \overline{\delta_p u})$ generates the same ideal); at an inactive prime, $x$ is invertible. After fixing the first fixed digits, these coordinate changes remove all higher fixed digits from the row and witness equations (for the primed B\'ezout row, the unit factors $u/a$ and $u$ absorb into the solution). A variable satisfying $t^p = t$ over $k$ represents an $\F_p$-indexed idempotent partition, so the remaining fixed digits are represented by $\LC(T, \F_p)$, while the remaining Witt coordinates are represented by the perfection $B_*$ of the union of truncated algebras. Since both sides are perfect, Yoneda yields the ring isomorphism with $\LC(T, \F_p) \otimes_{\F_p} B_* = \LC(T, B_*)$.

Solving for one unimodular entry on each standard open and for a witness value on $D(x)$ or $D(e)$ covers the solution space by localized polynomial charts before perfection, with dense common open where both entries are units; taking the directed union over finite sets of chains proves geometric integrality of $B_*$ and regularity of $x$. Modulo $x$, the relations $\bar\lambda(\bar l - \bar m \bar X) = 1$ and $\bar k e = 1$ hold, so for $H = D$ the open $D(\bar\lambda e)$ contains $V(x)$ and identifies there with a localization of $\operatorname{Perf}(C'[x])$ for a domain $C'$ in the remaining variables. Setting all $p$-power roots of $x$ to zero still leaves a nonempty localized polynomial chart, so the reduced divisor $V(x)$ is integral.

Put $W = W(B_*)$. Regularity of $x$ implies inductively that $y w \in p^j W \implies w \in p^j W$, so $W/(y)$ is $p$-torsion-free. If $z \in \bigcap_j ((y) + p^j W)$ with $z \equiv y w_j \pmod{p^j}$, then $w_{j+1} \equiv w_j \pmod{p^j}$ and $z = y \lim w_j$, proving $p$-adic separatedness; lifting compatible classes modulo $(y, p^j)$ recursively proves $p$-adic completeness.

Near $V(p, y)$, the witness congruence makes $\delta_p y$ a unit, so $y$ is a \emph{distinguished} element of $W$ in the sense of Bhatt--Scholze~\cite[Lemmas~2.24--2.25, Theorem~3.10]{BS22}. Explicitly, in $W/(y)$ we have $[x] = p \eta$ with $\eta \equiv -a_1 \pmod p$ a unit modulo $x$, hence a unit by completeness. Assign $x$ order $1$ along the integral reduced divisor $V(x)$ (computed on $D(\bar\lambda e)$ via $x^{1/p^j}$-order divided by $p^j$, gluing uniquely across $D(x)$); every nonzero element of $B_*$ has a well-defined order $r \in \Z[1/p]_{\ge 0}$. For any nonzero $z \in W/(y)$, factor out the maximal power $p^n$ by separatedness, write the reduction as $x^r b$ ($0 \le r < 1$, $b \notin (x)$), and lift using $p = [x^r][x^{1-r}]/\eta$ to obtain $z = p^n [x^r] v$ with $v \notin (x)$. Because $V(x)$ is integral and the principal ideals $(p^n [x^r])$ are nested, $v(z) = n + r \in \Z[1/p]$ is a genuine valuation on $W/(y)$ with nonnegative elements precisely $W/(y)$, ruling out any integral element of negative valuation in $(W/(y))[1/p]$.
\end{proof}

From Lemma~\ref{lem:digits-cut}, regularity of $x$ gives integer-flatness of $H/(y)$, so $H/(y)$ embeds into its domain rationalization $H_\Q/(y)$ and is a domain. For $H = D$, any fraction integral over $D/(y)$ lies in the normal rationalization $D_\Q/(y)$; clearing an integer denominator, every inactive prime is already invertible on $D/(y)$, while at an active prime Lemma~\ref{lem:digits-cut}(2) cancels the $p$-power denominator on every fixed-digit fibre. On each first-digit piece, the truncated cut is $\LC(T, W_j(B_*)/(y))$ (as $y$ is independent of the remaining fixed digits and truncation commutes with $\LC(T, -)$), so vanishing modulo $p^j$ on all fibres implies vanishing modulo $p^j$ in $D/(y)$. Thus $D/(y)$ is a \emph{normal domain}, and restriction to its function field is fully faithful on finite \'etale schemes.

\subsection{Descent of the generic cover and inertia at every prime}
\label{subsec:generic-inertia}

Let $D_\Q = B_D[X]$, $K = \Frac(B_D)$, and $t = -c/\lambda \in K$. The arrow $D \to K[X]$ induces the inclusion of $D/(y)$ into its function field $K$. Consider
\[
  P_0 = \Q[t_j : j \in \Lambda], \qquad
  P' = P_0\bigl[z_j, z_j^{-1}, (z_j - t_j)^{-1} : j \in \Lambda\bigr],
\]
with shifts translating indices and mark $X - t_0$. Then $P'$ is faithfully flat over $P_0$, each tensor power $(P')^{\otimes_{P_0} m}$ is generated by rational units (via $t_j = z_j - (z_j - t_j)$), and adjoining $X$ to the first three powers yields admissible tests with all \v{C}ech maps and cuts $(P')^{\otimes_{P_0} m}$. Restricting a cartesian finite system to $P'[X]$ and using its \v{C}ech comparisons gives affine faithfully flat descent~\cite[Tag~0244]{Stacks} to a finite \'etale object over $P_0$, which by finite presentation and geometric simple connectivity of characteristic-zero affine space descends uniquely to $\Spec \Q$. Pulling back along $P'[X] \to K[X]$ ($t_j \mapsto \psi_j t$, $z_j \mapsto 1$) identifies the generic action on $D/(y)$ with a constant $\Gal(\Qb/\Q)$-action.

Because $K$ is regular over $\Q$, this $\Gal(\Qb/\Q)$-action is unique (along with its morphisms) and extends over the rational cut $D_\Q/(y)$ by normality. For an active prime $p \in P$, set $K_0 = \widehat{\Q_p^{\nr}}$. Take $\varpi = p$, and at $p = 2$ take \emph{both} $\varpi = 2$ and $\varpi = -2$, and let $L_\varpi$ be the $p$-adic completion of $\bigcup_{n \ge 1} K_0(\varpi^{1/p^n})$. Each stage is Eisenstein, so $L_\varpi$ is a perfectoid field with algebraically closed residue field. Evaluating into $W(\OO_{L_\varpi}^\flat)$ at $X = 0$, $(\lambda, c) = (1, [\varpi^\flat] - \varpi)$ (where the second digit is a unit for either sign of $\varpi$, choosing constant witness inverse to the correction mod $p$ and generic splitting residues, translating along $e_p$, and setting $(0, 1)$ on all other chains) gives a map $D/(y) \to \OO_{L_\varpi}$. Because $\OO_{L_\varpi}$ is strictly henselian, the cover splits over $L_\varpi$. By Krasner approximation, the finite Galois extension $F / K_0$ cut out by the inertia action embeds into every $L_\varpi$ (hence into some finite stage $K_0(\varpi^{1/p^n})$).

Any nontrivial finite Galois subextension of $K_0(\varpi^{1/p^n}) / K_0$ has $p$-power degree and admits a cyclic quotient of order $p$; at the first appearance of a degree-$p$ subextension, its compositum with the preceding stage is the full last step and is Galois over that preceding stage. For odd $p$, this places $\zeta_p$ inside a $p$-power extension of $K_0$, impossible since $[K_0(\zeta_p) : K_0] = p - 1$. For $p = 2$, if $\sqrt b$ ($b \in K_0$) first appears after step $1$, then $b$ divided by the preceding radical uniformizer is a square, forcing odd normalized valuation; hence the unique quadratic subfield of the $\varpi$-tower is $K_0(\sqrt\varpi)$. Moreover, no larger Galois subfield exists in the positive tower $K_0(2^{1/2^\infty})$: a second quadratic step over $K_0(\sqrt 2)$ would by the same odd-valuation argument be $K_0(2^{1/4})$, whose Galois closure contains $i = \sqrt{-1}$, contradicting uniqueness of $K_0(\sqrt 2)$. Thus one positive tower leaves the quadratic possibility $K_0(\sqrt 2)$, and the negative tower $K_0((-2)^{1/2^\infty})$ removes it because $-1$ is a nonsquare in $K_0$ (as $(X+1)^2 + 1 = X^2 + 2X + 2$ is Eisenstein). (In contrast, a perfectoid point with algebraically closed fraction field splits every finite separable algebra and cannot detect ramification.) Consequently, inertia acts trivially at every retained prime $p$, so the generic action is unramified over $R_P$ and extends uniquely across $D/(y)$ by normality.

\subsection{Finite-stage limits, root covers, and descent of maps}
\label{subsec:stage-descent}

Given a test $A$ and any needed scalars $f$, adjoin independent $\Lambda$-translated variables $z_f$, invert $z_f$ and $z_f - f$ with all translates, and close under $\psi_g$ and $\delta_p$, forming an admissible faithfully flat extension $A^+$ and its independent tensor square $A^{++}$ (reflecting equality and period of ideals). We establish the equalizer for maps in $\FLC$:
\begin{equation}
  \Hom_{E_A}(F, G) \longrightarrow \Hom_{E_{A^+}}(F, G) \rightrightarrows \Hom_{E_{A^{++}}}(F, G).
  \label{eq:map-equalizer}
\end{equation}

Put $B_0 = A/I$ (either a $\Q$-algebra or a $\Z_{(p)}$-algebra for its unique active prime $p$). Approximate $L$ by finitely generated subgroups $L_0 \subseteq L$ and $A^+/I$ by $L_0$-stable stages $B_i$: in the rational case, adjoin finitely many $L_0$-orbits of free symbols with both inversions; in the $p$-local case, take finitely many families of $p$-chains indexed by $L_0 + \Z e_p$, include the full free $p$-lift algebra of those chains, and invert the two elements at finitely many indices and their $L_0$-translates. Then $\varinjlim_i B_i = A^+/I$ (and similarly for $A^{++}/I$).

\begin{lemma}[Passage through finite stages]
\label{lem:stage-limit}
Let $E_i$ classify the observation theory of Definition~\ref{def:observation-site} for $(B_i, L_i)$ (with vertical normalization whenever a pure period $m e_p$ lies in $L_i$). In the $2$-category of topoi,
\[
  E_{A^+} \;\simeq\; \varprojlim_i E_i, \qquad
  \FLC(E_{A^+}) \;\simeq\; \varinjlim_i \FLC(E_i),
\]
and for objects $P_i, Q_i \in \FLC(E_i)$ with pullbacks denoted by subscripts, $\varinjlim_{j \ge i} \Hom_{E_j}(P_j, Q_j) \simeq \Hom_{E_{A^+}}(P, Q)$. The same holds compatibly for $E_{A^{++}}$ and for $E_A$ as $L_i \subseteq L$ varies.
\end{lemma}

\begin{proof}
Directing the stages by enlarging $L_i$, families, and inversion lists makes all transition maps respect transports and vertical Frobenius powers. Any finite diagram of finitely presented \'etale charts over $\varinjlim_i B_i$, finite covers (quasi-compactness gives a finite unit-ideal witness for emptiness of the closed complement), and finitely many twists spreads to a common stage $i$. Thus models of the theory at the limit correspond naturally in any test topos to compatible systems of stage models, proving $E_{A^+} \simeq \varprojlim_i E_i$.

For $\FLC$ and $\Hom$, any coherent formula, functional relation, or finite coherent derivation uses only finitely many chart and transport symbols, hence descends to a finite stage. An object $P \in \FLC(E_{A^+})$ is trivialized on a finite cover by syntactic objects (since $1$ is quasi-compact); on each coherent overlap, a local transition table is a finite partition into complemented (hence quasi-compact, hence coherent) subobjects. The finite partitions, inverse laws, and triple-overlap cocycles therefore descend to a common stage $i$, where effective descent produces $P_i \in \FLC(E_i)$. Applying the same spreading to morphism tables on a common finite trivializing cover yields surjectivity and injectivity in $\varinjlim_{j \ge i} \Hom_{E_j}(P_j, Q_j)$.
\end{proof}

\begin{lemma}[Primitive-root cover and local constancy of transport exponents]
\label{lem:root-cover}
On a $p$-local cut $E_A$, fix a prime $\ell \ne p$. The primitive $\ell$th-root object $\mu_\ell^{\mathrm{prim}}$ covers the terminal object of $E_A$, and the transport maps define an internal character $\chi : L \to (\Z/\ell\Z)^\times$ via $\tau_h(\zeta) = \zeta^{\chi(h)}$. Over $\mu_\ell^{\mathrm{prim}}$, the restriction of $\chi$ to every finitely generated subgroup $L_0 \subseteq L$ is locally constant (so on $L$ it is coordinatewise locally constant), and on any vertical piece $\chi(m e_p) = p^m \bmod \ell$ for $m e_p \in L_0$. The same holds at every stage $E_i$.
\end{lemma}

\begin{proof}
Since $\ell$ is invertible in $B_0$, the scheme of primitive $\ell$th roots is finite \'etale surjective, so clause~(2) of Definition~\ref{def:observation-site} yields a covering epimorphism. On its slice with universal root $\zeta$, $b \mapsto \zeta^b$ identifies $(\Z/\ell\Z)^\times$ with $\mu_\ell^{\mathrm{prim}}$. Since the root scheme and power maps descend from $\Z_{(p)}$, transport preserves powers and defines $\chi(h)$ independently of $\zeta$, satisfying $\chi(h+k) = \chi(h)\chi(k)$ and $\chi(m e_p) = p^m \bmod \ell$ on vertical pieces by clauses~(3)--(4). Evaluating $\chi$ on finitely many generators of $L_0$ partitions the cover into clopens fixing $\chi|_{L_0}$.
\end{proof}

\begin{proof}[Proof of the equalizer~\eqref{eq:map-equalizer} and completion of Theorem~\ref{thm:one-leg}]
Using Lemma~\ref{lem:stage-limit}, descend $F, G \in \FLC(E_A)$ to a common base stage, any proposed map upstairs to a stage of $E_{A^+}$, and its double equality to a larger stage of $E_{A^{++}}$ carrying both variable lists. On a rational piece (including the clopen rational part when $L_0 \cap \Z e_p \ne 0$), substituting nonzero integer constants on each $L_0$-orbit avoiding the finitely many forbidden scalars gives local equivariant sections covering the base. On a $p$-local piece (the vertical part when $L_0 \cap \Z e_p \ne 0$, or the whole cut when $L_0 \cap \Z e_p = 0$), pick a prime $\ell \ne p$ with $\ell - 1$ exceeding the number of representative inversions, pass to the clopen partition of $\mu_\ell^{\mathrm{prim}}$ fixing $\chi|_{L_0}$ (Lemma~\ref{lem:root-cover}), and for each representative $r$ modulo $L_0 + \Z e_p$ and nonzero $b_r \bmod \ell$, substitute
\[
  z_{r + h + n e_p} \longmapsto \zeta^{b_r \chi(h) p^n} \qquad (h \in L_0,\; n \in \Z),
\]
computing negative powers of $p$ modulo $\ell$. Because $\zeta_\ell \mapsto \zeta_\ell^p$ lifts Frobenius on the finite \'etale algebra $\Z_{(p)}[\zeta_\ell]$, this substitution respects the entire integral chain algebra and all divided iterates, and each representative inversion excludes at most one $b_r$, giving a covering family of local equivariant sections over the pointed root chart. Applying this substitution in the second copy of $A^{++}$ while keeping the first copy free pulls back the double equality to show that the map upstairs is pulled back from its evaluation on the local sections, which glue uniquely and detect equality, establishing~\eqref{eq:map-equalizer}.

Every test with chosen witnesses receives an arrow from $D$ after passing to $A^+$, and any two choices compare via $D_2$ (after splitting the translation parameter if needed). Identifying a given $P \in \FLC(Y_1)$ with its unramified arithmetic model at the free chart $D$ (Section~\ref{subsec:generic-inertia}), the two comparisons on the connected double cut $D_2/(y)$ agree by the retraction and clopen equality of finite tables. The equalizer~\eqref{eq:map-equalizer} descends this identification, its inverse, and naturality from $A^+$ to every entry $A$ (including all enlargements of stabilizers, forcing common rank everywhere regardless of disconnectedness of individual cuts) and uniquely determines all morphisms from the free chart. Intersecting active lists across the common inactive diagram yields a unique unramified $\Gal(\Qb/\Q)$-action over $S$, inverse to scalar evaluation, completing the proof of Theorem~\ref{thm:one-leg}.
\end{proof}

\section{Two Positions Observed on One Common Base}
\label{sec:common-base}

\secguide{Switching to two positions on a single ring observed through one common small \'etale topos $\Spec A$, we prove that the entire pre-descent category collapses to $\Fin(\Pi)$ via scalar pullback.}

In Sections~\ref{sec:common-base}--\ref{sec:ordinary-descent} we work in the simultaneous convention ($\Lambda = \Z$) and allow two positions $I_1, I_2$ on the same ring $A$, each satisfying the single-position conditions of Section~\ref{subsec:tests-site}; for the repeated block, take a single position read twice. On a row $c \to e$, inequality conditions $s^a I_1 \ne s^b I_2$ are imposed at the source $c$, and a displacement $(a, b) \in \Z^2$ replaces $(I_1, I_2)$ by $(s^a I_1, s^b I_2)$ in both entries. On unequal sources, require inequality at every intermediate source. Now equip each two-leg test with \emph{one} observation: the small \'etale topos $(\Spec A)_{\et}$ (with no Frobenius lift imposed on finite covers).

\begin{proposition}[Common-base pre-descent category]
\label{prop:common-base}
On the whole two-position diagram, on unequal sources, on the repeated block, and on the domains of all finite paths and commutation squares of partial reselections on unequal sources, scalar pullback from $S$ induces an equivalence
\[
  \Fin(\Pi) \;\xrightarrow{\,\sim\,}\; \FLC
\]
before partial descent.
\end{proposition}

\begin{proof}
Each stated domain imposes finitely many source inequalities $s^a I_1 \ne s^b I_2$, stable under precomposition, satisfied by the free and doubled presentations $D, D_2$ (sharing $X$, and $a, b$ on $D_2$, with independent row and witness data for the two positions) and reflected by auxiliary extensions $A^+$. The ambient ring $D$ is a normal domain: $D_\Q$ is normal by its smooth integral charts, and each $D/p$ is perfect hence reduced, so if $x \in \Frac(D)$ is integral over $D$ with $m x \in D$ and $p \mid m$, clearing denominators yields $(m x)^n \equiv 0 \pmod p$, cancelling $p$ from $m$.

On rationalizations, taking $P_0$ with one bilateral family of roots per label and the splitting $P'$ of Section~\ref{subsec:generic-inertia}, affine faithfully flat descent along $P_0[X] \to P'[X]$ (keeping $X$ in the polynomial ring, with no diagonal divisor removed since source inequalities hold as ideal inequalities) descends any cartesian system to $\Spec \Q$, identifying the generic action on $D$ with a constant $\Gal(\Qb/\Q)$-action. At \emph{every} retained prime $p \ne 23$, setting $X = 0$, all rows $(0, 1)$, constant witnesses $h = 1, k = 0$, and generic splitting residues gives an evaluation $D \to W(\Fb_p)$ (no position need survive at this ambient point). Since $W(\Fb_p)$ is strictly henselian, the generic action is unramified at every $p \ne 23$ and extends across $D$ by normality. Ordinary faithfully flat descent along $A \to A^+$ on the ambient affine (using the double and retraction) descends the isomorphism and all morphisms globally, inverse to scalar pullback.
\end{proof}

\section{Exact Effect of Ordinary Partial Descent}
\label{sec:ordinary-descent}

\secguide{We define the total-lift comparison law on the common base via Proposition~\ref{prop:common-base} and show that ordinary partial descent yields $\Fin(\Pi \times \Zhat)$, with trivial restriction on repetition.}

Consider ordinary partial descent data on the common base of Section~\ref{sec:common-base}: a finite system equipped with invertible comparisons for the two slot moves on their domains, satisfying composition, inverse, identity, square commutation, and the prescribed simultaneous comparison induced by the lift $s$.

\paragraph{\emph{The total comparison law.}}
Reselection on the ambient chart fixes $\Spec A$, whereas the lift acts over $\Spec(s)$. Using Proposition~\ref{prop:common-base} to write the underlying system as the pullback of a finite \'etale $R$-algebra $E$, we identify the lift pullback via the canonical $R$-linear isomorphism
\begin{equation}
  s^*(E \otimes_R A) = (E \otimes_R A) \otimes_{A, s} A \;\xrightarrow{\,\sim\,}\; E \otimes_R A,
  \qquad (e \otimes a) \otimes b \longmapsto e \otimes s(a) b,
  \label{eq:total-law}
\end{equation}
which is well-defined because $s$ fixes $R$, and independent of the presentation by naturality and full faithfulness in Proposition~\ref{prop:common-base}. Comparing the simultaneous move to $s$ through~\eqref{eq:total-law} prescribes the identity on the common scalar fibre.

\begin{proposition}[Ordinary partial descent on the common base]
\label{prop:ordinary-descent}
With the total comparison law~\eqref{eq:total-law}, the whole and unequal-source partial-descent categories on the common base are each equivalent to
\begin{equation}
  \Fin(\Pi \times \Zhat).
  \label{eq:pi-times-zhat}
\end{equation}
On the repeated block, the fixed total comparison leaves $\Fin(\Pi)$, and restriction from the whole diagram to repetition corresponds to $g \mapsto (g, 0)$ rather than the diagonal $\Pi \to \Pi^2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:common-base} applied to the move domains, the two unit-move comparisons on an arithmetic object $E$ are two $\Pi$-equivariant permutations $u_1, u_2$ of its finite fibre. Checking the square and total laws on the joint domain (which contains the free test and detects all maps) yields $u_1 u_2 = u_2 u_1 = \id$. Conversely, any single $\Pi$-equivariant permutation $u$ (necessarily of finite order, hence defining a continuous $\Zhat$-action commuting with $\Pi$) determines comparisons $u^{a-b}$ for displacement $(a, b)$, including longer moves via intermediate unequal-source domains. Intertwiners are precisely $(\Pi \times \Zhat)$-equivariant maps, giving~\eqref{eq:pi-times-zhat}; forgetting $u$ on repetition gives $g \mapsto (g, 0)$.
\end{proof}

This is the standard finite-cover calculation for a free $\Z$-quotient acting trivially on the underlying arithmetic category; compare Kucharczyk--Scholze~\cite[Proposition~2.22]{KS18} for the profinite quotient attached to an abstract group action.

\section{An Obstruction for Every Connected Single Observation with Ordinary Descent}
\label{sec:c3-obstruction}

\secguide{We prove that for any connected observation topos with ordinary partial descent in either lift convention, any nontrivial relative displacement character into $C_3$ (or $C_\ell$, $\ell \notin \{2, 11, 23\}$) produces a sectionless torsor obstructing even an unlabelled equivalence with $\Fin(\Pi^2)$.}

\begin{proposition}[Relative-character $C_3$-torsor obstruction]
\label{prop:c3-obstruction}
Let $Z$ be a nonempty connected observation topos before descent (possibly a diagram topos), equipped with ordinary partial descent for displacements $(a, b) \in \Lambda^2$ in either convention of Section~\ref{subsec:tests-site} (allowing correspondences). Suppose there exists a homomorphism $\alpha : \Lambda \to C_3 = \Z/3\Z$ such that all imposed comparison relations agree after applying $\alpha$ to the relative displacement $a - b$, some nonempty move domain has $\alpha(a - b) \ne 0$, and the translations below satisfy any prescribed comparisons on finite constants. Then the finite descent category is not equivalent to $\Fin(\Pi^2)$, even by an unlabelled equivalence.
\end{proposition}

\begin{proof}
On the common base of Proposition~\ref{prop:ordinary-descent}, this is simply the quotient $\Zhat \twoheadrightarrow C_3$. In general, endow the constant right $C_3$-torsor on $Z$ with the comparisons
\[
  x \longmapsto x + \alpha(a - b) \pmod 3.
\]
These commute with the right $C_3$-action, compose by addition, and equal the identity on simultaneous moves ($a = b$); naturality on individual sections forces any natural total comparison on finite constants to be the identity. The object is locally trivial (trivialized on itself by taking differences) and admits no descended section: by connectedness of $Z$, any pre-descent section is a single constant value, whereas a nonzero translation fixes no element on the nonempty domain where $\alpha(a - b) \ne 0$.

Categorically, the map from this object to the terminal object is epic (detected after forgetting comparisons by faithfulness), and the action identifies its product with the constant group $C_3$ with its square. Because finite constant sets and torsor axioms are determined by finite coproducts of the terminal object, any equivalence of categories preserves $C_3$-torsors and the existence of sections. In $\Fin(\Pi^2)$, however, a $C_3$-torsor corresponds to a continuous homomorphism $\Pi^2 \to C_3$, which is necessarily trivial because $\Pi^{\ab} \cong \Z_{23}^\times \cong \Z/22\Z \times \Z_{23}$ (Section~\ref{subsec:prime-indexed-moves}) has no quotient of order $3$; hence every $C_3$-torsor in $\Fin(\Pi^2)$ admits a section, a contradiction.
\end{proof}

\begin{remark}[General prime $\ell$ and contrast with $\F_q$]
The identical proof applies to $C_\ell = \Z/\ell\Z$ for every prime $\ell \notin \{2, 11, 23\}$ (since $22 = 2 \cdot 11$). Over a geometrically connected variety $X / \F_q$, the analogous twist is absorbed by the surjective degree character $\pi_1(X) \twoheadrightarrow \Zhat \twoheadrightarrow C_\ell$; over $S = \Spec \Z[1/23]$, no such degree character exists. Notice also that the torsor is already trivial on the repeated block ($a = b$), so imposing compatibility with repetition cannot remove it.
\end{remark}

\section{What Remains True with Extra Return Relations}
\label{sec:normalizer}

\secguide{Even when extra return laws exclude the constant twists of Proposition~\ref{prop:c3-obstruction}, an elementary normalizer identity obstructs joint surjectivity whenever two projected nonabelian regular torsors coincide before descent, whereas imposing the arithmetic return directly on the common base eliminates the required descent object.}

Prescribing an individual stationary return can violate the hypothesis of Proposition~\ref{prop:c3-obstruction}. For a proposed common regular torsor, a dichotomy then arises: if the required comparisons exist, the normalizer calculation below prevents independent monodromy; if the return law forbids the comparisons, a required descent object is missing.

\begin{proposition}[Common-torsor normalizer obstruction]
\label{prop:common-torsor}
Let $Z$ be a connected pointed topos before descent, with commuting partial changes acting by endomorphisms and invertible comparisons. Let $Q$ be a finite nonabelian quotient of $\Pi$, and suppose the descent objects include the two projected copies of a regular finite $Q$-torsor together with the projected maps. If the two underlying $Q$-torsors on $Z$ are isomorphic before descent, then the comparisons cannot produce joint surjectivity onto $Q^2$.

The same conclusion holds for partial correspondences provided that each endpoint pullback preserves the component partition of the combined torsor and that, on a nonempty domain for each commutation square, \emph{all} vertex pullbacks (including the intermediate vertices in both composites) preserve that partition. Arbitrary additional comparison equations are permitted as long as invariant unions of connected pieces still descend.
\end{proposition}

Here preserving the component partition means that the pullbacks of the connected pieces remain connected and nonempty (automatic on the unequal open of the common base by Proposition~\ref{prop:common-base}, and unnecessary for global endomorphisms).

\begin{proof}
Put $G = Q \times Q$ and let $T$ be the combined right $G$-torsor on $Z$. Choosing compatible fibre trivializations, the pre-descent monodromy image $H \le G$ lies in the diagonal subgroup $\diag(Q)$ because the two underlying $Q$-torsors are isomorphic. The finite set of connected pieces of $T$ is canonically the transitive right $G$-set $H \backslash G$.

Each comparison induces a right $G$-equivariant permutation of these pieces: for global endomorphisms, pulling back the partition yields the same number of nonempty connected pieces (since each piece has positive constant rank over connected $Z$), so no piece splits; for partial correspondences, the preserved-partition hypothesis on all vertices of a nonempty commutation square yields well-defined commuting permutations on $H \backslash G$ (natural comparisons preserve partition labels by naturality).

If the descended $G$-torsor were connected, these commuting permutations would act transitively on $H \backslash G$, because any proper invariant union of pieces would descend to a nontrivial complemented subobject. However,
\[
  \Aut_G(H \backslash G) = N_G(H) / H.
\]
Transitivity forces $N_G(H) = G$, so $H \trianglelefteq G$ and $G/H$ acts regularly on itself. A commuting transitive subgroup of regular translations forces $G/H$ to be abelian, hence $[Q, Q] \times [Q, Q] \subseteq H$. Because $Q$ is nonabelian, $[Q, Q] \ne 1$, contradicting $H \subseteq \diag(Q)$. Thus the descended $G$-torsor cannot be connected, ruling out joint surjectivity onto $Q^2$.
\end{proof}

\begin{example}[$S_3$ witness and the stationary $(2, 5)$-test]
\label{ex:stationary-25}
The splitting field of $t^3 - t - 1$ (discriminant $-23$, irreducible modulo $2$) defines a finite \'etale $S_3$-torsor over $R = \Z[1/23]$ with $\Frob_2$ a $3$-cycle. On the common base of Proposition~\ref{prop:common-base}, $H = \diag(S_3)$ satisfies $N_{S_3^2}(\diag(S_3)) = \diag(S_3)$ (since $Z(S_3) = 1$), so all $6$ connected components survive every torsor-compatible comparison, whereas the independent $S_3^2$-torsor has $36$ sheets and is connected.

For a concrete stationary test, let $\Z_{(2, 5)}$ denote the \emph{semilocalization at $2$ and $5$} (obtained by inverting all integers prime to $10$), take $s = 1$, and set
\[
  A = \bigl\{f \in \Q[X] : f(0), f(1) \in \Z_{(2, 5)}\bigr\},
\]
with ideals $I_1 = (5X - 2)$ and $I_2 = (2X - 5)$. The determinant $|5 \cdot (-5) - (-2) \cdot 2| = 21$ is a unit in $\Z_{(2, 5)}$; at $X = 0$ the active values are $-2$ and $-5$ with unit divided corrections $\delta_2(-2) = -3$ and $\delta_5(-5) = 624 \equiv 4 \pmod 5$, at $X = 1$ both values are units at $2$ and $5$, and each spectator is inactive at the opposite prime, with affine interpolation supplying the witnesses. Requiring the first return on the cubic sheets to have order $3$ while fixing the spectator contradicts the identity comparison on the common scalar torsor: imposing the return directly eliminates the required descent object (so the hypothesis of Proposition~\ref{prop:common-torsor} fails because the object is missing), whereas reading the return by an external convention leaves the $6$-component obstruction of Proposition~\ref{prop:common-torsor} intact.
\end{example}

\begin{remark}[Scope of the common-torsor hypothesis: ringed topoi vs.\ bare geometric morphisms]
\label{rem:ringed-vs-bare}
The common-torsor hypothesis holds whenever both scalar pullbacks factor through one structural morphism to $S_{\et}$ before descent. For any locally ringed topos $(Z, \OO)$, local morphisms to the Zariski locally ringed space $S = \Spec R$ correspond bijectively to ring homomorphisms $R \to \Gamma(Z, \OO)$ (unique if one exists because $S \to \Spec \Z$ is a monomorphism). For local morphisms of ringed topoi to $S_{\et}$, the pullback of a finite \'etale $R$-algebra's represented sheaf identifies with its sheaf of $\OO$-valued solutions (checked after an \'etale cover splitting the algebra, since maps from a finite product to a local ring locally select one factor); thus any two such scalar legs yield isomorphic torsors. (A Zariski structure map alone does not supply \'etale observations on an arbitrary topos.)

In contrast, for \emph{bare} geometric morphisms of topoi, the conclusion fails: the two closed points at $2$ and $5$ define bare geometric morphisms $B\Zhat \to S_{\et}$ sending the generator of $\Zhat$ to $\Frob_2$ (a $3$-cycle) and $\Frob_5$ (a transposition) on the cubic, giving non-isomorphic torsors. Proposition~\ref{prop:common-torsor} requires only an isomorphism of the two underlying $Q$-torsors before descent, with no compatibility with the partial comparisons.
\end{remark}

\section{Stationary Comparisons and the Pre-Descent Image}
\label{sec:stationary}

\secguide{We formulate and prove the elementary finite-group bounds forced on the pre-descent monodromy image by stationary Frobenius returns, first for a single shift generator per slot and then for commuting prime-indexed shifts.}

\subsection{A single move}
\label{subsec:single-move}

We record the elementary finite-group argument explicitly, since the collection of returning primes required depends precisely on the abelianization $Q^{\ab}$.

Fix a finite quotient $\Pi \twoheadrightarrow Q$ and set $G = Q \times Q$. Work on a nonempty connected pointed geometry before descent. Let $T$ be the combined right $G$-torsor of the two regular $Q$-torsors, choose a fibre point of $T$, and let $H \le G$ be the monodromy image before descent. The connected components of $T$ are then labelled by the right $G$-set $H \backslash G$.

Assume there is a single shift generator per slot and that these moves generate the component action, subject to the following two hypotheses:
\begin{enumerate}
\item[(H1)] The comparisons are invertible and compatible with the right torsor actions, and the commuting moves act by well-defined commuting permutations on the connected pieces of $T$. (For global endomorphisms this follows from the component-partition argument of Proposition~\ref{prop:common-torsor}; for correspondences it suffices that both pullbacks of the component partition have nonempty connected pieces and that every vertex pullback on a nonempty commutation square also preserves this partition.) Invariant unions of pieces descend, and the descended $G$-torsor is connected (as required under recognition).
\item[(H2)] At every prime $p$ in a stated collection $P$ of retained primes, there is a period-one loop consisting of \emph{one positive first-slot move} and paths of degree zero in the original geometry. In particular, on the finite torsor $T$, the stationary return has the same component permutation as that generator. Paths within the original geometry are permitted on either side, as is conjugating the based return by a descended path. The loop's image in $G$ lies in a conjugate of the coset $(\Frob_p, 1) H$ (in particular, is conjugate to $(\Frob_p, 1)$), with the two labels fixed. Use the analogous second-slot law or the fixed total comparison. For the profinite limiting assertion, assume these hypotheses hold on every finite quotient $Q$ with the same underlying geometry.
\end{enumerate}

A fixed point of an ideal in a test list does not by itself supply a fixed point of an observation upstairs: hypothesis~(H2) concerns the actual return loop on the observed torsor $T$, and a prime-dependent closing path of variable displacement does not suffice.

\begin{proposition}[Single-move pre-descent image]
\label{thm:single-move}
Under hypotheses~\textup{(H1)--(H2)}, suppose the returning primes form a nonempty set $P$ whose Frobenius images $\{\Frob_p : p \in P\}$ in $Q^{\ab}$ are not contained in any coset of a proper subgroup of $Q^{\ab}$ (for each slot where the return law is used). Then $H = G$. Assuming the corresponding hypotheses for all finite quotients $Q$ of $\Pi$, the pre-descent monodromy image in $\Pi^2$ is all of $\Pi^2$.
\end{proposition}

\begin{proof}
The commuting permutations on $H \backslash G$ act transitively, because any proper invariant union of connected pieces would descend to a nontrivial complemented subobject of the connected descended $G$-torsor. Since these permutations are right $G$-equivariant, they belong to $\Aut_G(H \backslash G) = N_G(H)/H$. Transitivity forces $N_G(H) = G$, so $H \trianglelefteq G$. Then $G/H$ acts regularly on itself, and a commuting transitive subgroup of regular translations forces $G/H$ to be abelian. Consequently,
\[
  [Q, Q] \times [Q, Q] \subseteq H.
\]

Write $\rho : G \to G/H$ for the quotient homomorphism, and let $a \in G/H$ be the class of the first-slot shift generator. A degree-zero path preserves each connected piece, a comparison shifts pieces by $a$, and conjugation of a based return has no effect after passing to the abelian quotient $G/H$. With a consistent transport convention (reversing all conventions replaces $a$ by $a^{-1}$), hypothesis~(H2) gives
\[
  \rho(\Frob_p, 1) = a \qquad (p \in P),
\]
using only membership of the loop image in $(\Frob_p, 1)H$. Hence $(\Frob_p \Frob_q^{-1}, 1) \in H$ for all $p, q \in P$. In any abelian group, the subgroup generated by pairwise differences of a nonempty subset is the smallest subgroup admitting a coset that contains the subset. By hypothesis, the differences of $\{\Frob_p : p \in P\}$ generate all of $Q^{\ab}$. Combined with $[Q, Q] \times \{1\} \subseteq H$, this yields $Q \times \{1\} \subseteq H$ and $a = 1$. (When $P$ is the full set of retained primes, the hypothesis on $Q^{\ab}$ holds automatically by Chebotarev density~\cite{Sut21}.) Applying the symmetric second-slot law---or noting that the fixed total comparison makes the second generator act by $a^{-1} = 1$, after which transitivity forces $G/H = 1$---gives $H = G$. Finally, the pre-descent profinite image in $\Pi^2$ is closed, and product quotients $Q^2$ are cofinal among finite quotients of $\Pi^2$ by taking common refinements, proving that the full pre-descent image is $\Pi^2$.
\end{proof}

\begin{example}[Two-prime witness for $Q = S_3$]
\label{ex:S3-witness}
The cubic $t^3 - t - 1$ has discriminant $-23$, is irreducible modulo $2$, and factors modulo $5$ as $(t - 2)(t^2 + 2t + 3)$ with irreducible quadratic factor (discriminant $2$, a nonsquare modulo $5$). Thus in $Q = S_3$, $\Frob_2$ is a $3$-cycle and $\Frob_5$ is a transposition. Their signs exhaust $S_3^{\ab} \cong \Z/2\Z$, even though neither prime represents the identity conjugacy class. Hence the two primes $\{2, 5\}$ satisfy the exact coset hypothesis of Proposition~\ref{thm:single-move} and already kill the first abelian factor once $[S_3, S_3] = A_3$ is in $H$. Note that the stationary $(2, 5)$-test of Section~\ref{sec:normalizer} realizes two active labels on opposite slots; comparing two first-slot moves requires that test together with its relabelling, and the existence of the asserted return loops upstairs still has to be verified on any proposed observation.
\end{example}

\begin{remark}[Limits of Proposition~\ref{thm:single-move}]
Proposition~\ref{thm:single-move} constrains only the \emph{image} before descent; it does not detect a kernel of pre-descent monodromy, extra covers, or failure of descent. Neither higher-period returns $a^{k_p}$ with variable exponents $k_p$ nor components permuted differently across distinct move domains force a single class $a$. Nor does the proposition imply that the geometry must be a product over sets.
\end{remark}

\subsection{One move for each prime}
\label{subsec:prime-indexed-moves}

Put $C_{\cyc} = \Z_{23}^\times$ and let $\chi : \Pi \to C_{\cyc}$ be the $23$-adic cyclotomic character. By the Kronecker--Weber theorem~\cite{Sut15} and the conductor criterion, every finite abelian extension of $\Q$ unramified outside $\{23, \infty\}$ has conductor dividing a power of $23$, while all $23$-power cyclotomic extensions are unramified over $S = \Spec \Z[1/23]$. Hence $\Pi^{\ab} = C_{\cyc}$, sending $\Frob_p$ to $p \in \Z_{23}^\times$. Derived subgroups of profinite groups below denote closed derived subgroups.

\begin{proposition}[Minimal pre-descent image for prime-indexed moves]
\label{prop:prime-indexed-min}
Suppose the path and comparison hypotheses~\textup{(H1)--(H2)} hold separately for each prime-indexed generator $e_p$ ($p \ne 23$), with both stationary slot laws at every retained prime $p$ and with simultaneous motion trivial on connected pieces. Let $H_\infty \le \Pi^2$ be the closed pre-descent monodromy image. Then $[\Pi, \Pi]^2 \subseteq H_\infty$, and there exists a closed subgroup $B \le C_{\cyc}$ such that
\begin{equation}
  H_\infty = \bigl\{(g, h) \in \Pi^2 : \chi(g)\chi(h)^{-1} \in B\bigr\}.
  \label{eq:H-infty}
\end{equation}
In particular, the smallest pre-descent image compatible with these hypotheses is
\begin{equation}
  H_{\min} = \Pi \times_{C_{\cyc}} \Pi = \bigl\{(g, h) \in \Pi^2 : \chi(g) = \chi(h)\bigr\}.
  \label{eq:H-min}
\end{equation}
\end{proposition}

\begin{proof}
Applying the component-transitivity and normality argument of Proposition~\ref{thm:single-move} on every finite product quotient $Q^2$ shows that $H_\infty$ is normal in $\Pi^2$ with abelian quotient, so $[\Pi, \Pi]^2 \subseteq H_\infty$. Consequently, $H_\infty$ is the preimage of a closed subgroup of $(\Pi^{\ab})^2 = C_{\cyc}^2$. For each retained prime $p \ne 23$, the two stationary return classes $(\Frob_p, 1)$ and $(1, \Frob_p)$ multiply to $(\Frob_p, \Frob_p)$, whose image in the component quotient is trivial because simultaneous motion acts trivially on pieces. Thus the image of $H_\infty$ in $C_{\cyc}^2$ contains $(p, p)$ for every $p \ne 23$. Since every unit residue modulo $23^n$ has a positive integer representative prime to $23$ (or by Chebotarev density), the elements $(p, p)$ generate the closed diagonal $\Delta(C_{\cyc}) \le C_{\cyc}^2$. Because the ratio homomorphism $(u, v) \mapsto u v^{-1}$ on $C_{\cyc}^2$ has kernel exactly $\Delta(C_{\cyc})$, closed subgroups of $C_{\cyc}^2$ containing $\Delta(C_{\cyc})$ correspond bijectively to closed subgroups $B \le C_{\cyc}$, yielding~\eqref{eq:H-infty} and minimality of~\eqref{eq:H-min}.
\end{proof}

On the $S_3$ witness of Example~\ref{ex:S3-witness}, the image of $H_{\min}$ in $S_3^2$ is the equal-sign subgroup of order $18$ (whereas the diagonal has order $6$). Thus any geometric candidate realizing prime-indexed descent must already separate the order-$3$ ($A_3$) parts of the two scalar $S_3$-torsors before descent, with relative component group $C_{\cyc}$ and displacement homomorphism
\begin{equation}
  \omega : \Lambda = \bigoplus_{p \ne 23} \Z e_p \longrightarrow C_{\cyc},
  \qquad (n_p)_p \longmapsto \prod_p p^{n_p}.
  \label{eq:omega-map}
\end{equation}
A surjective image calculation alone cannot rule out an extra kernel; with a one-leg slice, that kernel check becomes the base-change condition~(PBC) of Section~\ref{sec:kunneth}.

\section{The Finite Reciprocity Condition}
\label{sec:reciprocity}

\secguide{We derive the congruence-continuity constraint that full recognition imposes on relative displacement characters under prime-indexed shifts, contrast it with discrete prime-indexed descent, and identify the exact abelian reciprocity quotient involved.}

\subsection{The character congruence test}

Assume that recognition identifies the stationary loops in the \emph{descended} fundamental group with conjugates of $(\Frob_p, 1)$ for the first-slot move $e_p$ and $(1, \Frob_p)$ for the second-slot move, so that the stationary law applies to \emph{every} descended finite system (as holds under the hypotheses of Proposition~\ref{prop:prime-indexed-min}).

\begin{proposition}[Congruence continuity of relative characters]
\label{prop:reciprocity-char}
Under the hypotheses above, let a constant torsor before descent under a finite abelian group $A_1$ carry a comparison character $\alpha : \Lambda \to A_1$ on relative displacements (trivial on simultaneous motion). Then $\alpha$ factors continuously through~\eqref{eq:omega-map} and the quotient $C_{\cyc}/B$ of~\eqref{eq:H-infty}:
\begin{equation}
  \alpha = \bar\alpha \circ \omega, \qquad \bar\alpha : C_{\cyc}/B \longrightarrow A_1.
  \label{eq:char-factorization}
\end{equation}
In the minimal case $B = 1$, this is equivalent to the existence of a \emph{single} integer $n \ge 1$ such that $\alpha$ vanishes on every displacement $(n_p)_p \in \Lambda$ satisfying $\prod_p p^{n_p} \equiv 1 \pmod{23^n}$. In particular, every order-$3$ character $\alpha : \Lambda \to \Z/3\Z$ must be excluded.
\end{proposition}

\begin{proof}
Because the torsor is constant before descent, its descended character $\phi : \Pi^2 \to A_1$ vanishes on $H_\infty$. Degree-zero paths contribute trivially on a constant torsor, so the stationary loop law in the descended group gives $\alpha(e_p) = \phi(\Frob_p, 1)$ for all $p \ne 23$. By Proposition~\ref{prop:prime-indexed-min}, $\phi$ factors through a continuous homomorphism $\bar\alpha : \Pi^2 / H_\infty \cong C_{\cyc}/B \to A_1$, and comparing values on the generators $e_p$ yields~\eqref{eq:char-factorization}. When $B = 1$, continuity into the discrete finite group $A_1$ means $\ker(\bar\alpha)$ is open in $C_{\cyc} = \Z_{23}^\times$, hence contains $1 + 23^n \Z_{23}$ for a single $n \ge 1$; conversely, since $\omega(\Lambda)$ surjects onto $(\Z/23^n\Z)^\times$, vanishing on that congruence kernel defines a unique continuous $\bar\alpha$. Finally, $|(\Z/23^n\Z)^\times| = 22 \cdot 23^{n-1}$ is coprime to $3$, ruling out all nonzero characters into $\Z/3\Z$.
\end{proof}

\begin{remark}[Failure of discrete prime-indexed descent]
The congruence test~\eqref{eq:char-factorization} is genuinely stronger than assigning the correct Frobenius on projected covers. Define $\alpha : \Lambda \to \Z/3\Z$ by $\alpha(e_2) = 1$ and $\alpha(e_p) = 0$ for all $p \ne 2, 23$. For every $n \ge 1$, the displacement $22 \cdot 23^{n-1} e_2$ maps under $\omega$ to $2^{22 \cdot 23^{n-1}} \equiv 1 \pmod{23^n}$, yet $22 \cdot 23^{n-1} \equiv 2^{n-1} \not\equiv 0 \pmod 3$, so $\alpha(22 \cdot 23^{n-1} e_2) \ne 0$. Giving the constant $C_3$-torsor opposite slot translations by $\alpha$ satisfies composition, commutation, and triviality on simultaneous motion; this is precisely Proposition~\ref{prop:c3-obstruction} applied to ordinary prime-indexed descent on any connected observation with a nonempty first $e_2$-move domain. Only a geometric law on \emph{all} covers forcing the continuous factorization~\eqref{eq:char-factorization} eliminates this torsor.
\end{remark}

\subsection{Which part of global reciprocity enters}
\label{subsec:idele-reciprocity}

A displacement $(n_p)_p \in \Lambda$ encodes a positive rational number $\prod_p p^{n_p}$ supported away from $23$, and its image in $(\Z/23^n\Z)^\times$ is that rational reduced modulo $23^n$. Thus~\eqref{eq:char-factorization} is precisely continuity for the $23$-adic congruence topology.

To relate this to global class field theory~\cite[Chapter~VI]{Neu99}, write an idele $x = (x_\infty, (x_\ell)_\ell) \in \A_\Q^\times$ (with $v_\ell(\ell) = 1$) and divide by the rational number
\[
  r = \sgn(x_\infty) \prod_\ell \ell^{v_\ell(x_\ell)} \in \Q^\times.
\]
This produces a unique representative with positive real entry and all finite entries units, giving the canonical decomposition
\[
  \A_\Q^\times / \Q^\times \;\cong\; \R_{>0} \times \Zhat^\times,
\]
where the first coordinate is the idele norm $|x|_{\A}$. Under the arithmetic Artin normalization, the cyclotomic projection to $\Z_{23}^\times$ sends $(t, u)$ to $u_{23}^{-1}$. Indeed, the uniformizer idele $\pi_p$ (entry $p$ at $p \ne 23$, $1$ elsewhere) divides by $r = p$ to give real coordinate $1/p$ and $23$-adic unit $1/p$, whose image $u_{23}^{-1}$ is $p$. These uniformizer classes generate $\Z_{23}^\times$ densely after dividing out the connected factor $\R_{>0}$ and units away from $23$ (which act trivially by continuity and unramifiedness away from $23$), while $(-1, 1, \dots)$ gives complex conjugation. Note that $\omega$ uses these \emph{uniformizer ideles}; a diagonal rational idele has trivial class.

In this context, Clausen~\cite[\S 1, Theorem~1.2, Remark~1.5, \S\S 5--6]{Cla26} recalls the idele-class description of the Weil abelianization $W_\Q^{\ab}$ in \S 1, develops class formations and Weil groupoids in \S\S 5--6, and constructs a connected condensed anima $X_\Q$ with $\pi_1(X_\Q) = W_\Q$ (while Remark~1.5 separates its geometric interpretation from that construction). Neither $W_\Q$ nor $W_\Q^{\ab}$ by itself specifies a pair of leg morphisms. Similarly, Scholze's ongoing lecture notes~\cite[p.~26, paragraph before Definition~3.6, and Definition~3.6]{Sch26} introduce the stack of norms $\cN$ and define $T_C^{\Weil} = (T_C \times \cN)/F_C^\Z$ in the finite-field model, where Frobenius dilates the real norm coordinate by $q$, and discuss a global $\R_{\ge 1}$-rescaling action and Gestalt reformulation on pp.~33--34 and 51--52. Any continuous action of the connected factor $\R_{>0}$ on a fixed finite set is trivial, and although a quotient circle can carry finite loop monodromy, neither fact enforces the $23$-adic congruences between displacements at \emph{distinct} primes. A missing geometric input is a mechanism forcing the finite actions of distinct prime displacements to factor through this reciprocity quotient.

\section{Five Tests of Candidate Geometries}
\label{sec:five-tests}

\secguide{We test five concrete candidates against the derived-subgroup, cover, and leg criteria of Sections~\ref{sec:stationary}--\ref{sec:reciprocity}: the integral big Witt ring, the Witt multiplication quotient stack, the $23$-power cyclotomic tower, the Habiro ring, and a common tilt of two untilts at distinct primes.}

\subsection{Big Witt ghosts and the quotient stack by units}
\label{subsec:witt-tests}

We distinguish two very different objects attached to big Witt vectors over $R = \Z[1/23]$.

\begin{proposition}[Two-ghost Witt seam and extra non-scalar cover]
\label{prop:witt-seam}
Let $D_{12}$ be the image of the first two ghost coordinates $(w_1, w_2)$ on $W(\Z)[1/23]$. Then:
\begin{enumerate}
\item $D_{12} \cong R \times_{\F_2} R$, and $\Spec D_{12}$ is the union of two closed copies of $S$ glued along $\Spec \F_2$.
\item Gluing two copies of the regular $S_3$-torsor $P$ of $t^3 - t - 1$ along $\Spec \F_2$ via left multiplication by the $3$-cycle $c = \Frob_2 \in S_3$ yields a connected finite \'etale $S_3$-torsor on $\Spec D_{12}$ not pulled back from $S$. Pulling back along $(w_1, w_2) : \Spec W(\Z)[1/23] \to \Spec D_{12}$ retains non-scalar monodromy on the connected component containing the two ghost sections.
\item Nevertheless, any pair of legs on $\Spec W(\Z)[1/23]$ induced by $R$-scheme morphisms to $S$ coincides on scalar $S_3$-torsors, violating the order-$18$ bound of Proposition~\ref{prop:prime-indexed-min}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), $w_1 = x_1$ and $w_2 = x_1^2 + 2 x_2$, so the ghost image in $R \times R$ is defined by the single congruence $w_1 \equiv w_2 \pmod 2$, giving $D_{12} = R \times_{\F_2} R$ (compare Borger~\cite[Figure~1 and~(0.0.2)]{Bor11} at $p = 2$). The two closed copies of $S$ cover $\Spec D_{12}$ because the product of their defining ideals vanishes. By Milnor patching for finite projective modules~\cite[Tag~0D2J]{Stacks} (and proper surjective descent / van Kampen for gluing along closed subschemes~\cite[Expos\'e~IX, 4.12 and~5.1]{SGA1},~\cite{Sti06}), finite \'etale $D_{12}$-algebras correspond equivalently to pairs of finite \'etale $R$-algebras with an isomorphism of their reductions modulo $2$.

For~(2), take the regular right $S_3$-torsor $P$ of $t^3 - t - 1$ on both vertices, identify its fibre over $\F_2$ with $S_3$ so that $\Frob_2$ acts by left multiplication by the $3$-cycle $c$, and glue by left multiplication by $c$ instead of the identity. This commutes with $\Frob_2$ and with right $S_3$-translations, hence defines a right $S_3$-torsor on $\Spec D_{12}$. It is connected since both vertex restrictions are connected and meet over $\F_2$. It is not pulled back from $S$: any right-torsor automorphism of $P$ over $S$ commutes with both the right $S_3$-action and the full left monodromy $S_3$, so is the identity; even forgetting the torsor structure, vertex automorphisms are right translations, whose differences cannot equal left multiplication by the noncentral element $c$. Pulling back along $(w_1, w_2)$ restricts along the two ghost sections (which meet at the same mod-$2$ point) to the same twisted gluing, so the pullback remains connected and non-scalar on that connected component.

For~(3), $S = \Spec \Z[1/23] \to \Spec \Z$ is a monomorphism, so any two scheme maps $\Spec W(\Z)[1/23] \to S$ coincide, forcing their pulled-back $S_3$-torsors to coincide and have image inside $\diag(S_3)$ rather than $H_{\min}$.
\end{proof}

\begin{proposition}[Finite covers of the Witt unit quotient stack]
\label{prop:witt-quotient-stack}
For the multiplication quotient stack $[\WW / \WW^\times]$ of the big Witt scheme $\WW = \Spec R[x_1, x_2, \dots]$ over $R$, the ordinary finite \'etale category satisfies
\[
  \FLC([\WW / \WW^\times]) \;\simeq\; \Fin(\Pi).
\]
\end{proposition}

\begin{proof}
Because $\WW \cong \A_R^\infty$ is an infinite polynomial ring over $R$, its finite \'etale covers all come from $S$: over $\Q$ this follows by finite presentation and complex simple connectivity of affine space, evaluating at the zero section produces an integral candidate over $S$, and normality of the polynomial ring extends the generic isomorphism globally (and identically for morphisms).

For the unit subscheme $\WW^\times \subset \WW$, the triangular ghost identity over the universal torsion-free ring implies that in the $n$th Witt multiplication polynomial $(xy)_n$, the unknown inverse coordinate $y_n$ appears linearly with coefficient $w_n(x)$. Hence an inverse exists successively if and only if every ghost polynomial $w_n(x)$ is invertible, so $\WW^\times$ is obtained by inverting all ghost polynomials in $R[x_1, x_2, \dots]$ and is therefore an integral domain. Thus the action chart $\WW^\times \times_R \WW$ is connected. Any descent comparison between the two pullbacks of a scalar cover on $\WW^\times \times_R \WW$ agrees with the identity along the identity section $\{1\} \times \WW$, hence everywhere by clopenness of the equalizer. Conversely, every cover from $S$ descends, giving $\FLC([\WW / \WW^\times]) \simeq \Fin(\Pi)$.
\end{proof}

Thus $[\WW/\WW^\times]$ yields neither the desired abelian base nor independent derived subgroups for structural legs.

\subsection{The $23$-power cyclotomic tower and the Habiro ring}
\label{subsec:cyclotomic-habiro}

\begin{proposition}[Nonabelian quotients of the cyclotomic tower and Habiro ring]
\label{prop:cyclotomic-habiro}
\leavevmode
\begin{enumerate}
\item Let $R_\infty = R[\mu_{23^\infty}]$ and $S_\infty = \Spec R_\infty$. Then $\pi_1^{\et}(S_\infty)$ admits a continuous surjection onto $C_3 = \Z/3\Z$ (and the same holds at every finite stage $R[\mu_{23^m}]$, $m \ge 1$). In particular, $\pi_1^{\et}(S_\infty)$ is not isomorphic to $C_{\cyc} = \Z_{23}^\times$.
\item For the Habiro completion $\cH = \varprojlim_n \Z[q]/((1-q)\cdots(1-q^n))$, evaluation at $q = 1$ splits the structural inclusion $R \to \cH[1/23]$, so the connected component through $q = 1$ surjects onto $\Pi$ (and hence onto $S_3$).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), the splitting field $E$ of $t^3 - t - 1$ is the classical Hilbert class field of $\Q(\sqrt{-23})$~\cite{CF67}. Its maximal abelian subfield is $\Q(\sqrt{-23})$, which has conductor $23$ and therefore already lies in $\Q(\mu_{23})$ (hence in $\Q(\mu_{23^m})$ for every $m \ge 1$). Thus $E \cap \Q(\mu_{23^\infty}) = \Q(\sqrt{-23})$, so $\Gal(E(\mu_{23^\infty})/\Q(\mu_{23^\infty})) \cong A_3 \cong C_3$. Because $R_\infty$ is a filtered union of normal cyclotomic integer rings with $23$ inverted, the two degree-$3$ components of the splitting torsor extend as connected finite \'etale $C_3$-covers over $R[\mu_{23^m}]$ ($m \ge 1$) and over $R_\infty$. Since $|(\Z/23^n\Z)^\times| = 22 \cdot 23^{n-1}$ is coprime to $3$, $C_{\cyc}$ admits no such quotient.

For~(2), setting $q = 1$ defines a ring retraction $\cH[1/23] \to R$ of the structural map $R \to \cH[1/23]$, inducing a split surjection on \'etale fundamental groups onto $\Pi \twoheadrightarrow S_3$.
\end{proof}

Notice that descending $S_\infty$ by its full deck group $C_{\cyc}$ recovers $S$ and retains the scalar $S_3$-cover, whereas retaining only the deck group $C_{\cyc}$ as a group of labels produces an abelian action that cannot support two independent $A_3$ directions (compare Le~Blanc~\cite{LeB26} on simultaneous power comparisons over $\Z[\mu_\infty]$).

\subsection{Two untilts at distinct primes}
\label{subsec:two-untilts}

\begin{proposition}[No common tilt for distinct residue characteristics]
\label{prop:two-untilts}
In the common-tilt untilt functor of Scholze--Weinstein~\cite[Definition~10.1.3]{SW20}, a pair of untilts of residue characteristics $p \ne q$ has no geometric point.
\end{proposition}

\begin{proof}
At any purported geometric point, let $K^\flat$ be the common nonzero perfectoid tilt of positive characteristic. An untilt of residue characteristic $p$ forces $\operatorname{char}(K^\flat) = p$ by the inverse-limit construction $\varprojlim_{x \mapsto x^p} \OO_K / p$; an untilt of residue characteristic $q$ forces $\operatorname{char}(K^\flat) = q$. For $p \ne q$, B\'ezout's identity yields $1 = 0$ in $K^\flat$, a contradiction (compare Scholze~\cite[Warning~5.1, p.~36]{Sch26}).
\end{proof}

In particular, the stationary $(2, 5)$-test cannot occur on a common tilt, and while an ordinary scheme can carry two quotient rings of characteristics $2$ and $5$, its two structural maps to $S$ still coincide and fail the derived-subgroup test.

\section{A Formal Cyclotomic Model}
\label{sec:formal-model}

\secguide{We prove the finite-cover product formula $\pi_1(\cA \boxtimes \cB) \simeq \pi_1(\cA) \times \pi_1(\cB)$ for connected pointed coherent topoi, build the continuous cyclotomic deck-descent model realizing $\Fin(H_{\min})$ and $\Fin(\Pi^2)$, and contrast it with the affine tensor product $R_\infty \otimes_R R_\infty$.}

Put $C = C_{\cyc} = \Z_{23}^\times$, $U_m = (\Z/23^m\Z)^\times$, $N = \ker(\chi : \Pi \to C)$, and $N_m = \ker(\Pi \to U_m)$ for $m \ge 1$. Choose compatible geometric points on $S_m = \Spec R[\mu_{23^m}]$ and $S_\infty = \Spec R_\infty$. Each $S_m \to S$ is a connected finite \'etale $U_m$-torsor with $\pi_1^{\et}(S_m) = N_m$. Since finite \'etale algebras and morphisms over $R_\infty = \varinjlim_m R[\mu_{23^m}]$ spread to some finite stage by finite presentation, we have $\pi_1^{\et}(S_\infty) = \bigcap_m N_m = N$ by the following elementary limit fact.

\begin{lemma}[Profinite intersection colimit]
\label{lem:profinite-limit}
Let $J_1 \supseteq J_2 \supseteq \cdots$ be a decreasing sequence of open subgroups of a profinite group $G$ with intersection $J = \bigcap_m J_m$. Then restriction induces an equivalence of categories $\varinjlim_m \Fin(J_m) \xrightarrow{\,\sim\,} \Fin(J)$.
\end{lemma}

\begin{proof}
Any continuous action of $J$ on a finite set factors through the image of $J$ in $G/V$ for some open normal subgroup $V \trianglelefteq G$. By compactness, the decreasing images of $J_m$ in the finite group $G/V$ stabilize at the image of $J$, extending the action to $J_m$ for large $m$. Applying the same stabilization to pairs of actions and maps of their underlying finite sets gives full faithfulness.
\end{proof}

\subsection{The coherent product lemma and continuous deck descent}
\label{subsec:product-descent}

Write $\cE_m = (S_m)_{\et}$ and $\cE_\infty = (S_\infty)_{\et}$, and denote the product of topoi over $\mathrm{Set}$ by $\boxtimes$. We use the profinite fundamental group of finite locally constant objects throughout~\cite[Tag~0BMQ]{Stacks}.

\begin{lemma}[Finite covers of a product of coherent topoi]
\label{lem:product-pi1}
Let $\cA$ and $\cB$ be connected pointed coherent topoi. Then the two projections induce an isomorphism of profinite fundamental groups
\begin{equation}
  \pi_1(\cA \boxtimes \cB) \;\xrightarrow{\,\sim\,}\; \pi_1(\cA) \times \pi_1(\cB).
  \label{eq:product-pi1}
\end{equation}
In particular,~\eqref{eq:product-pi1} holds for connected locally connected coherent topoi. For connected compact Hausdorff spaces $X, Y$, the same isomorphism holds for finite covering spaces of $X \times Y$ without local connectedness.
\end{lemma}

\begin{proof}
\emph{Step 1: Rectangle site and Galois category.} Present $\cA$ and $\cB$ by sites of coherent objects with finite covering families. The rectangle site (pairs $(U, V)$ with componentwise finite limits and topology generated by finite covers in either coordinate) presents $\cA \boxtimes \cB$ by the universal property: a left-exact continuous functor out of the rectangle site is determined by its restrictions to $(U, 1)$ and $(1, V)$ since $(U, V) = (U, 1) \times (1, V)$. Coherence ensures enough points (by Deligne's theorem), also on every coherent slice. For any connected coherent topos, $\FLC$ with a chosen point forms a Galois category: ranks are locally constant hence constant, complemented subobjects are locally subsets of a finite fibre so splitting into nonempty summands terminates by rank, finite limits and quotients compute on simultaneous trivializations, and fibre evaluation is exact and conservative since equality and invertibility loci are clopen.

\emph{Step 2: Grids and finite tables.} Every covering sieve of a rectangle $(U, V)$ contains the leaves of a finite tree of generating covers (the sieves with this property form a topology by grafting and base change). By induction on tree depth, every such tree refines to a product grid $\{(U_i, V_j)\}$ of separate covers $\{U_i \to U\}$ and $\{V_j \to V\}$: after a first-coordinate cover $\{U_i \to U\}$, refine each subtree over $(U_i, V)$ to a grid, compose the first-coordinate covers with $U_i \to U$, and take the common fibre-product refinement of the finitely many second-coordinate covers of $V$.

Now let $f : (U, V) \to F$ be a morphism to a constant finite set $F$. Refining a trivializing cover yields a grid $\{(U_i, V_j)\}$ on which $f$ is constant on each cell. For a pair of points $(x, y)$ in the slices over $U$ and $V$, $f(x, y)$ depends only on which $U_i$ contain $x$ and which $V_j$ contain $y$. Hence as $x$ varies, only finitely many functions $y \mapsto f(x, y)$ occur. Choosing finitely many points $y_1, \dots, y_r$ separating these functions partitions $U$ into finitely many clopens on which the functions agree; doing the same for $V$ shows that $f$ is constant on a product of two finite clopen partitions (since pairs of points detect equality). In particular, setting $U = 1, V = 1$ proves that $\cA \boxtimes \cB$ is connected.

\emph{Step 3: Descent in the first variable.} Let $P \in \FLC(\cA \boxtimes \cB)$ have rank $n$, trivialized on a grid $\{(U_i, V_j)\}$. Fix $j$. The first-variable descent transitions over $V_j$ are morphisms $(U_i \times U_k, V_j) \to \fS_n$ with identical second coordinate. By Step~2, passing to a common finite clopen subdivision $\{V_b\}$ of $V_j$ makes every transition function pulled back from $U_i \times U_k$. Choosing a point in each nonempty slice $V_b$ verifies the identity and triple-overlap cocycle laws in $\cA$; gluing constant covers on $U_i$ yields $P_b \in \FLC(\cA)$ whose pullback to $\cA \boxtimes (\cB/V_b)$ has identical descent data to $P$, hence is isomorphic to $P|_{V_b}$ by effective descent along $\{U_i \to 1\}$.

\emph{Step 4: Hom sheaves and residual descent in the second variable.} Given $P_0, P_1 \in \FLC(\cA)$ and coherent $V \in \cB$, we claim that $\Hom_{\cA \boxtimes (\cB/V)}(\mathrm{pr}_1^* P_0, \mathrm{pr}_1^* P_1)$ equals sections over $V$ of the constant finite set $\Hom_\cA(P_0, P_1)$ (finite by faithful fibre evaluation). Indeed, trivializing $P_0, P_1$ on a common cover $\{U_i\}$ and applying Step~2 to the finitely many local transition tables refines $V$ into clopens on each nonempty piece of which evaluation at a point verifies first-variable descent to a morphism in $\cA$, and conversely such morphisms glue across partitions. The same applies to isomorphisms.

It follows that $P_b \cong P_c$ whenever $V_b \times V_c$ is nonempty. For each isomorphism class of $P_b$, the union of images of the corresponding $V_b$ is complemented in $\cB$; connectedness of $\cB$ leaves a single isomorphism type $P_0$. Identifying every $P_b$ with $P_0$, the overlap comparisons are sections over $V_b \times V_c$ of the constant finite group $A_0 = \Aut_\cA(P_0)$ satisfying the cocycle condition. Gluing copies of the regular right $A_0$-set along these left translations defines a finite locally constant right $A_0$-torsor in $\cB$, whose fibre carries a \emph{continuous} action of $\pi_1(\cB)$ by finite Galois duality. Choosing a basepoint of this torsor yields a continuous homomorphism $\pi_1(\cB) \to A_0$ acting on the fibre of $P_0$ and commuting with $\pi_1(\cA)$. Conversely, any pair of commuting continuous actions of $\pi_1(\cA)$ and $\pi_1(\cB)$ determines $P_0 \in \FLC(\cA)$ and a right $A_0$-torsor in $\cB$, along whose trivializations copies of $P_0$ glue; the Hom-sheaf calculation shows this is an equivalence respecting the fibre functors and projections, proving~\eqref{eq:product-pi1}.

\emph{Step 5: Compact Hausdorff spaces.} If $X, Y$ are connected compact Hausdorff spaces and $P \to X \times Y$ is a finite covering space, fix $y \in Y$ and cover $X \times \{y\}$ by finitely many trivializing rectangles $U_i \times V$ with a common open neighbourhood $V$ of $y$. By normality of $X$, shrink $U_i$ to open sets $W_i$ covering $X$ with $\overline W_i \subset U_i$. On each compact overlap $\overline W_i \cap \overline W_k$, the open locus where the transition agrees with its value at $y$ contains $(\overline W_i \cap \overline W_k) \times \{y\}$, hence contains $(\overline W_i \cap \overline W_k) \times V'$ for a smaller neighbourhood $V'$ of $y$. Thus $P|_{X \times V'}$ is pulled back from $P|_{X \times \{y\}}$. Likewise, maps between two pullbacks from $X$ are locally constant in $y$, so the same isomorphism-type and $A_0$-torsor argument applies without local connectedness or path lifting.
\end{proof}

Applying Lemma~\ref{lem:product-pi1} to the coherent small \'etale topoi of the connected affine schemes $S_m, S_\infty, S$ gives $\FLC(\cE_\infty \boxtimes \cE_\infty) \simeq \Fin(N^2)$ and $\pi_1(S_{\et} \boxtimes S_{\et}) \simeq \Pi^2$.

To define \emph{continuous deck descent} without replacing a profinite group by its abstract discrete group, take at each finite level $m \ge 1$ the product $\cE_m \boxtimes \cE_m$, descend by $D_m = \Delta U_m$ or $U_m^2$, and pass to the filtered colimit of these finite-system categories along pullback. In $\cE = S_{\et} \boxtimes S_{\et}$, the exterior product $T_m$ of the two cyclotomic $U_m$-torsors is a $U_m^2$-torsor whose slice is $\cE_m \boxtimes \cE_m$. Effective descent along the finite torsor $T_m \to T_m / D_m$ identifies $D_m$-equivariant finite systems on $\cE_m \boxtimes \cE_m$ with $\FLC(\cE / (T_m / D_m))$, whose fundamental group is the preimage of $D_m$ in $\Pi^2$. By Lemma~\ref{lem:profinite-limit}, passing to the colimit yields $\Fin(H_{\min})$ for diagonal descent ($D_m = \Delta U_m$) and $\Fin(\Pi^2)$ for full descent ($D_m = U_m^2$), with residual quotient $C^2 / \Delta C \cong C$.

\begin{remark}[Splitting caveat]
Diagonal descent yields the short exact sequence
\[
  1 \longrightarrow N^2 \longrightarrow H_{\min} \longrightarrow C \longrightarrow 1.
\]
A continuous splitting of this sequence projects to a continuous splitting of $\chi : \Pi \to C$, which deck actions alone do not provide; hence one should \emph{not} write $H_{\min} \cong N^2 \rtimes C$. By contrast, $(n, g) \mapsto (ng, g)$ gives a genuine split semidirect product $N \rtimes \Pi \xrightarrow{\,\sim\,} H_{\min}$ with conjugation action, avoiding any assumption on the splitting of $\chi$.
\end{remark}

\subsection{What the formal model does and does not realize, and the affine tensor product}
\label{subsec:formal-vs-tensor}

For each $p \ne 23$, the automorphism $\sigma_p(\zeta) = \zeta^p$ on all $23$-power roots of unity defines a compatible deck automorphism over $R$ reducing to Frobenius modulo $p$. Hence $\sigma_p \times 1$ and $1 \times \sigma_p$ give actual commuting deck changes on $\cE_\infty \boxtimes \cE_\infty$ with diagonal simultaneous change and relative classes $p, p^{-1} \in C$. However, this model builds independence directly into the topos product $\boxtimes$ over $\mathrm{Set}$; it neither derives independence from a connected arithmetic geometry nor constructs stationary paths or comparisons on a cut diagram.

Moreover, replacing the topos product $\cE_\infty \boxtimes \cE_\infty$ by the ordinary affine tensor product $S_\infty \times_S S_\infty = \Spec(R_\infty \otimes_R R_\infty)$ fails completely:

\begin{proposition}[Failure of the affine tensor product $R_\infty \otimes_R R_\infty$]
\label{prop:affine-tensor}
There is a canonical ring isomorphism
\begin{equation}
  R_\infty \otimes_R R_\infty \;\xrightarrow{\,\sim\,}\; \LC(C, R_\infty),
  \qquad a \otimes b \longmapsto \bigl(g \mapsto a \, g(b)\bigr),
  \label{eq:affine-tensor}
\end{equation}
where $\LC(C, R_\infty)$ denotes locally constant functions on $C = \Z_{23}^\times$ with discrete values in $R_\infty$. Every connected component of $\Spec(R_\infty \otimes_R R_\infty)$ is isomorphic to $S_\infty$, on which the two projections differ by a single deck automorphism $g \in C$ and therefore fail to produce $N^2$.
\end{proposition}

\begin{proof}
At finite level $m$ in the second factor, the Galois torsor identity gives $R_\infty \otimes_R R[\mu_{23^m}] \cong \prod_{u \in U_m} R_\infty$ via $a \otimes b \mapsto (a \, u(b))_u$. Taking the filtered union over $m \ge 1$ yields~\eqref{eq:affine-tensor}. A prime ideal of $\LC(C, R_\infty)$ selects an ultrafilter of clopens of the compact Hausdorff space $C$, hence a unique point $g \in C$, and contains the kernel of evaluation at $g$ (every function vanishing at $g$ vanishes on a clopen neighbourhood). Thus each connected component is a copy of $S_\infty$ indexed by $g \in C$ on which the two projections differ by $g$, so their joint image in $N^2$ is a graph up to base paths rather than $N^2$ (note $N \ne 1$ by Proposition~\ref{prop:cyclotomic-habiro}(1)).
\end{proof}

\section{The Geometric K\"unneth Problem}
\label{sec:kunneth}

\secguide{We state the exact-sequence equivalence characterizing two-leg recognition in terms of finite-cover K\"unneth over the cyclotomic tower, identify it with slice base change~(PBC) when a one-leg slice is present, and record why a stronger reading fails.}

The following formulation uses Galois duality and elementary exact-sequence comparisons of profinite groups; it makes no claim of an equivalence of entire \'etale topoi.

\begin{proposition}[Equivalence with finite-cover K\"unneth over the cyclotomic tower]
\label{prop:kunneth-equiv}
Suppose a connected pointed geometry $Z$ after descent has a Galois category of finite locally constant systems with profinite fundamental group $G$, equipped with two legs inducing $f = (f_1, f_2) : G \to \Pi^2$. For each $m \ge 1$, let $Z_m$ be the pointed product inside $Z$ of the pullbacks of the two cyclotomic $U_m$-torsors $S_m \to S$, and define $\FLC(Z_\infty) = \varinjlim_m \FLC(Z_m)$ (or require this continuity property of a geometric realization of the tower). Then the following are equivalent:
\begin{enumerate}
\item The two legs induce an equivalence $\Fin(\Pi^2) \xrightarrow{\,\sim\,} \FLC(Z)$.
\item Every $Z_m$ ($m \ge 1$) is connected, and the two lifted legs induce the finite-cover K\"unneth equivalence
\begin{equation}
  \Fin(N^2) \;\simeq\; \FLC(\cE_\infty \boxtimes \cE_\infty) \;\xrightarrow{\,\sim\,}\; \FLC(Z_\infty).
  \label{eq:tower-kunneth}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Set $q = (\chi, \chi) : \Pi^2 \to C^2$. Connectedness of $Z_m$ for all $m \ge 1$ is equivalent to transitivity of $G$ on every $U_m^2$, hence by compactness to surjectivity of $q f : G \to C^2$. In that case, $\pi_1(Z_m) = (q f)^{-1}(\ker(C^2 \to U_m^2))$, so by Lemma~\ref{lem:profinite-limit} the tower category $\FLC(Z_\infty)$ is $\Fin(\ker(q f))$. Comparing the two short exact sequences of profinite groups
\[
  \begin{array}{ccccccccc}
    1 & \longrightarrow & \ker(q f) & \longrightarrow & G & \xrightarrow{\;q f\;} & C^2 & \longrightarrow & 1 \\
      &                 & \downarrow &                & \downarrow f & & \Vert & & \\
    1 & \longrightarrow & N^2 & \longrightarrow & \Pi^2 & \xrightarrow{\;q\;} & C^2 & \longrightarrow & 1
  \end{array}
\]
shows by the five lemma that $f$ is a continuous bijection (hence an isomorphism of profinite groups by compactness) if and only if $\ker(q f) \to N^2$ is an isomorphism. Conversely, if $f$ is an isomorphism then $q f$ is surjective, so every $Z_m$ is connected and $\ker(q f) \xrightarrow{\,\sim\,} N^2$. By Lemma~\ref{lem:product-pi1} and Galois duality, this proves $(1) \iff (2)$.
\end{proof}

Applying the same exact-sequence argument to $Z_m / \Delta U_m$ characterizes the intermediate group $f^{-1}(H_{\min})$. On the repeated locus, a separate identification of the two legs with the same recognized leg is still needed to obtain the diagonal $\Pi \to \Pi^2$.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,194)(0,0)
  \put(0,0){\includegraphics{figures/fig2_cyclotomic_kunneth.pdf}}
  \put(118,176){\makebox(0,0){\scriptsize\bfseries Exact-Sequence K\"unneth (Prop.~\ref{prop:kunneth-equiv})}}
  \put(25,138){\makebox(0,0){\scriptsize $1$}}
  \put(76,138){\makebox(0,0){\scriptsize $\ker(qf)$}}
  \put(129,138){\makebox(0,0){\scriptsize $G$}}
  \put(175,138){\makebox(0,0){\scriptsize $C^2$}}
  \put(214,138){\makebox(0,0){\scriptsize $1$}}
  \put(151,146){\makebox(0,0){\tiny $qf$}}
  \put(25,92){\makebox(0,0){\scriptsize $1$}}
  \put(76,92){\makebox(0,0){\scriptsize $N^2$}}
  \put(129,92){\makebox(0,0){\scriptsize $\Pi^2$}}
  \put(175,92){\makebox(0,0){\scriptsize $C^2$}}
  \put(214,92){\makebox(0,0){\scriptsize $1$}}
  \put(151,100){\makebox(0,0){\tiny $q$}}
  \put(138,115){\makebox(0,0){\tiny $f$}}
  \put(118,57){\makebox(0,0){\scriptsize $f$ isom.\ $\iff$ $Z_m$ conn.\ \& $\ker(qf)\xrightarrow{\sim}N^2$}}
  \put(118,31){\makebox(0,0){\scriptsize $H_{\min}=\Pi\times_C\Pi$: order $18$ in $S_3^2$ (vs.\ $6$)}}
  \put(328,176){\makebox(0,0){\scriptsize\bfseries Product vs.\ Tensor \& (PBC)}}
  \put(328,144){\makebox(0,0){\scriptsize\bfseries Topos product $\cE_\infty \boxtimes \cE_\infty$}}
  \put(328,129){\makebox(0,0){\tiny $\pi_1 = N^2$ (Lemma~\ref{lem:product-pi1}); formal}}
  \put(328,96){\makebox(0,0){\scriptsize\bfseries Affine $R_\infty \otimes_R R_\infty$}}
  \put(328,81){\makebox(0,0){\tiny $\simeq \LC(C, R_\infty)$: graph fibres, not $N^2$}}
  \put(328,46){\makebox(0,0){\scriptsize\bfseries Slice $Y \to Z$ (Prop.~\ref{prop:pbc-equiv})}}
  \put(328,31){\makebox(0,0){\tiny (PBC) $\iff X^K \xrightarrow{\sim} X^M \iff K = M$}}
\end{picture}
\caption{Left: exact-sequence comparison of Proposition~\ref{prop:kunneth-equiv} reducing full two-leg recognition $G \xrightarrow{\sim} \Pi^2$ to connectedness of all cyclotomic pullbacks $Z_m$ and finite-cover K\"unneth on the tower. Right: contrast between the formal topos product $\cE_\infty \boxtimes \cE_\infty$ and the affine tensor product $R_\infty \otimes_R R_\infty$, together with the equivalence of slice base change~(PBC) and $K = M$.}
\label{fig:cyclotomic-kunneth}
\end{figure}

\begin{proposition}[Equivalence with slice base change~(PBC)]
\label{prop:pbc-equiv}
In the setting of Proposition~\ref{prop:kunneth-equiv}, suppose $f_2 : G \to \Pi$ is surjective, and suppose an independently defined connected pointed slice $i : Y \to Z$ has constant second leg and satisfies one-leg recognition \textup{(R1)}: $f_1 i_* : \pi_1(Y) \xrightarrow{\,\sim\,} \Pi$. Put $K = \ker(f_2)$ and $M = i_* \pi_1(Y) \subseteq K$. Let $\ell_2 : Z \to B\Pi$ denote the second leg into the classifying topos of continuous discrete $\Pi$-sets, and consider the base-change condition \textup{(PBC)}: for every finite local system $\cX \in \FLC(Z)$ with fibre $X$, the canonical map
\begin{equation}
  (\ell_{2*} \cX)_{\bar y} \longrightarrow \Gamma(Y, i^* \cX)
  \label{eq:pbc-map}
\end{equation}
is bijective. Then:
\begin{enumerate}
\item The map~\eqref{eq:pbc-map} identifies canonically with the inclusion $X^K \hookrightarrow X^M$, so \textup{(PBC)} holds if and only if $K = M$.
\item Consequently, under $f_2$ surjective and~\textup{(R1)}, all $Z_m$ are automatically connected, and the following are equivalent: \textup{(i)} $f : G \xrightarrow{\,\sim\,} \Pi^2$, \textup{(ii)} the tower K\"unneth equivalence~\eqref{eq:tower-kunneth}, and \textup{(iii)} \textup{(PBC)}.
\item Without~\textup{(PBC)}, the hypotheses~\textup{(R1)}, surjectivity of $f_2$, and the full relative cyclotomic quotient do not prevent an extra kernel: for any nontrivial finite group $F$, $G = \Pi^2 \times F$ with the evident projections and first-factor slice satisfies all of them while failing~\eqref{eq:tower-kunneth} on a regular $F$-set.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), connectedness of $Y$ and Galois duality identify $\Gamma(Y, i^* \cX) = X^M$. On the left side, for any finite continuous $\Pi$-set $T$, adjunction gives $\Hom_{B\Pi}(T, \ell_{2*} \cX) \cong \Hom_G(f_2^* T, X)$. Since $f_2$ is surjective, $G$-equivariant maps from $f_2^* T$ to $X$ are precisely $\Pi$-equivariant maps $T \to X^K$ (with the quotient $\Pi$-action on $X^K$). Since finite orbits generate $B\Pi$, the direct image $\ell_{2*} \cX$ is represented in $B\Pi$ by $X^K$, and the counit evaluates via the inclusion $X^K \hookrightarrow X^M$. If $K = M$, this is bijective; conversely, if $k \in K \setminus M$, closedness of $M$ yields an open normal subgroup $V \trianglelefteq G$ with $k \notin M V$, and the finite continuous $G$-set $X = G / M V$ has $e M V \in X^M \setminus X^K$.

For~(2), because $f_1(M) = \Pi$ and $f_2$ is surjective, $f(G)$ contains $\Pi \times \{1\}$ and maps onto the second factor, so $f$ is surjective and every $Z_m$ is connected. By~(R1), $f_1|_M : M \xrightarrow{\,\sim\,} \Pi$; thus $K = M$ implies $f_1|_K : K \xrightarrow{\,\sim\,} \Pi$, whence comparing short exact sequences over $f_2 : G \twoheadrightarrow \Pi$ proves $f : G \xrightarrow{\,\sim\,} \Pi^2$. Conversely, $f$ being an isomorphism implies $K = \ker(f_2) = \Pi \times \{1\} = M$. Combining with Proposition~\ref{prop:kunneth-equiv} gives the equivalence of~(i)--(iii). Assertion~(3) is immediate: $G = \Pi^2 \times F$ has $\ker(q f) = N^2 \times F \not\cong N^2$.
\end{proof}

Note that in a general ambient topos, identifying the stalk of a geometric direct image with the classifying-topos fibre $(\ell_{2*} \cX)_{\bar y}$ is an additional requirement, and an isomorphism of profinite fundamental groups does not determine an entire topos (e.g.\ a simply connected interval and a point share $\FLC$ but have different lattices of opens).

\paragraph{\emph{Open problem.}}
Construct a connected geometry with two lifted leg morphisms over $S$ (not built as a product over $\mathrm{Set}$) satisfying condition~(2) of Proposition~\ref{prop:kunneth-equiv}, together with commuting stationary Frobenius comparisons, effective descent, and diagonal repetition. Even a solution to this finite-cover problem would still leave open the arithmetic comparison for unrestricted rank-two cohomological correspondences.

\appendix

\section{An Obstruction to the Absolute Finite-Cover Category of Gelfand Stacks}
\label{app:gelfand}

\secguide{We test fixed-prime Gelfand stacks over $\Q_r$ against the descended finite-cover targets $\Fin(H_{\min})$ and $\Fin(\Pi^2)$ of Sections~\ref{sec:stationary}--\ref{sec:kunneth}, proving an obstruction in the presence of any finite-degree point, a separate scalar-leg obstruction, and a real-norm continuity test.}

\subsection{Which comparison is tested}

Keep $S = \Spec \Z[1/23]$, $\Pi = \pi_1^{\et}(S)$, $C = \Z_{23}^\times$, $N = \ker(\chi : \Pi \to C)$, and $S_\infty = S[\mu_{23^\infty}]$. Under the continuous cyclotomic descent of Section~\ref{sec:formal-model}, the required finite-cover groups are $N^2$ upstairs on $Y$, $H_{\min} = \Pi \times_C \Pi$ after diagonal descent, and $\Pi^2$ after full descent. Throughout this appendix, $\FLC(X)$ denotes the \emph{absolute} category of finite locally constant sheaves of sets in the slice topos of a Gelfand stack $X$ (distinguished from perfect modules, finite systems relative to a coefficient field, and covers after base change to $\C_r$).

\subsection{Obstruction from a finite-degree point over $\Q_r$}

Fix a prime $r$ for the analytic coefficient field $k = \Q_r$ (distinct in role from the moving prime $p$). In Ansch\"utz--Bosco--Le~Bras--Rodr\'iguez~Camargo--Scholze~\cite[\S 4.2]{ABLBRCS25}, Definition~4.2.6 introduces separable Gelfand rings over $\Q_r$, Remark~4.2.4 constructs the resulting $\infty$-topos, and Lemma~4.2.9 supplies the left-exact colimit-preserving Betti realization from condensed anima.

\begin{proposition}[Obstruction to the absolute finite-cover category over $\Q_r$]
\label{prop:gelfand-obstruction}
Let $X$ be a Gelfand stack over $k = \Q_r$ in the framework of~\cite[\S 4.2]{ABLBRCS25}. Suppose $X$ admits a morphism $\GSpec(K) \to X$ from a finite field extension $K/k$. Then the absolute category $\FLC(X)$ cannot be equivalent (as a category of finite covers) to $\Fin(H_{\min})$ or $\Fin(\Pi^2)$.
\end{proposition}

\begin{proof}
\emph{Step 1: Arithmetic side.} We claim that neither $\Pi^2$ nor $H_{\min} = \Pi \times_C \Pi$ admits a nonzero continuous homomorphism to $\Z / 3^j \Z$ for any $j \ge 1$. For $\Pi$, we have $\Pi^{\ab} = C = \Z_{23}^\times$, whose finite quotients have orders dividing $22 \cdot 23^{m-1}$ (coprime to $3$), settling $\Pi^2$. For $H_{\min}$, any continuous homomorphism $\gamma : H_{\min} \to \Z / 3^j \Z$ vanishes on the diagonal $\Delta(\Pi) \cong \Pi$. Its restriction to $N \times \{1\}$ is therefore a $\Pi$-conjugation-invariant continuous homomorphism $\beta : N \to \Z / 3^j \Z$. Let $J = \ker(\beta)$; then $J$ is closed normal in $\Pi$, and $N / J$ is central in $\Pi / J$. The quotient $(\Pi / J) / (N / J) \cong C$ is procyclic (since $(\Z / 23^m \Z)^\times$ is cyclic for every $m \ge 1$). Lifting a topological generator of $C$ to $\Pi / J$, the closed subgroup it generates together with the central subgroup $N / J$ generates $\Pi / J$; hence $\Pi / J$ is abelian. Because $N = [\Pi, \Pi]$ is the closed derived subgroup of $\Pi$, this forces $N / J = 1$, so $\beta = 0$. Since $\Delta(\Pi)$ and $N \times \{1\}$ generate $H_{\min}$, we obtain $\gamma = 0$. Therefore, in both $\Fin(H_{\min})$ and $\Fin(\Pi^2)$, every torsor under a constant cyclic group $\Z / 3^j \Z$ admits a section.

\emph{Step 2: Analytic side.} Choose $d = 3^j > [K : k]$, and let $L / k$ be the unramified cyclic extension of degree $d$ (obtained from the degree-$d$ residue field extension by unramified lifting~\cite{Sut16}). We verify that
\[
  f : \GSpec(L) \longrightarrow \GSpec(k)
\]
is a $\Z / d\Z$-torsor in the Gelfand-stack topology of~\cite[\S 4.2]{ABLBRCS25}. Equip $L$ with the induced analytic ring structure over $k$; by finite dimensionality, this is the usual complete finite extension $L$. Consequently, the affine morphism $f$ is proper in the analytic-ring sense, hence $!$-able with $f_! = f_*$ given by restriction of scalars; see Clausen--Scholze~\cite{CS24} and the six-functor formulation in Heyer--Mann~\cite{HM24} (compare also~\cite[\S 1.2, Definition~3]{Dau24}). Its right adjoint is coinduction $\RHom_k(L, -)$. Because $L/k$ is finite \'etale (hence finite free with perfect trace pairing), its relative dual identifies with itself, unaffected by analytic scalar extension since $L$ is a finite direct sum as a $k$-module; thus $f^!$ is ordinary extension of scalars. The unit $k \to L$ splits as a $k$-module map via the normalized trace $\frac{1}{d}\operatorname{Tr}_{L/k}$, so $L$ is descendable over $k$ (equivalently, applying this retraction to the first factor contracts the augmented Amitsur complex). By the descent criterion for finite families of $!$-able maps in~\cite[Remarks~4.2.2 and~4.2.5]{ABLBRCS25}, the finite \'etale \v{C}ech map is a cover, as is the split finite product cover by idempotent summands. The finite-dimensional identity $L \otimes_k L \cong \prod_{\Gal(L/k)} L$ and subcanonicality of affinoids~\cite[\S 4.2, following Lemma~4.2.7]{ABLBRCS25} therefore show that $f$ is a $\Z/d\Z$-torsor.

\emph{Step 3: Contradiction.} Pulling this $\Z/d\Z$-torsor back along $X \to \GSpec(k)$ gives a $\Z/d\Z$-torsor in $\FLC(X)$. If it admitted a section, restricting along $\GSpec(K) \to X$ would produce a $k$-morphism $\GSpec(K) \to \GSpec(L)$, i.e.\ a $k$-algebra embedding $L \hookrightarrow K$, contradicting $[L : k] = d > [K : k]$.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{prop:gelfand-obstruction}]
\leavevmode
\begin{enumerate}
\item Because the Betti realization of~\cite[Lemma~4.2.9]{ABLBRCS25} preserves the terminal object, the Betti realization of any pointed condensed anima (in particular, Clausen's pointed Weil--Moore anima~\cite[Theorem~1.2]{Cla26}) admits a $k$-point $\GSpec(k) \to X$, so $d = 3$ already obstructs obtaining $\Fin(H_{\min})$ or $\Fin(\Pi^2)$ in the absolute slice (and likewise for any quotient receiving a map from such a pointed object over $k$).
\item Proposition~\ref{prop:gelfand-obstruction} is strictly an obstruction to the \emph{absolute} finite-cover category over $\Q_r$; it says nothing about relative finite systems over $\GSpec(\Q_r)$ or about base change to an algebraically closed field $\C_r$ (over which the unramified torsors $\GSpec(L)$ already split).
\item The obstruction applies to the \emph{descended} targets $\Fin(H_{\min})$ and $\Fin(\Pi^2)$, not directly to $\Fin(N^2)$ (since $N$ admits a $C_3$ quotient by Proposition~\ref{prop:cyclotomic-habiro}(1)).
\end{enumerate}
\end{remark}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,194)(0,0)
  \put(0,0){\includegraphics{figures/fig3_witt_and_gelfand.pdf}}
  \put(103,176){\makebox(0,0){\scriptsize\bfseries Two-Ghost Witt Seam $D_{12}$ (\S\ref{subsec:witt-tests})}}
  \put(42,148){\makebox(0,0){\tiny $S$ ($w_1$)}}
  \put(42,84){\makebox(0,0){\tiny $S$ ($w_2$)}}
  \put(103,131){\makebox(0,0){\tiny $\Spec \F_2$}}
  \put(103,99){\makebox(0,0){\tiny glue $P$ by $c = \Frob_2$}}
  \put(103,60){\makebox(0,0){\scriptsize $D_{12} = R \times_{\F_2} R$: extra $S_3$-cover}}
  \put(103,32){\makebox(0,0){\scriptsize structural legs $\implies \diag(S_3)$}}
  \put(313,176){\makebox(0,0){\scriptsize\bfseries Fixed-Prime Gelfand (App.~\ref{app:gelfand})}}
  \put(257,141){\makebox(0,0){\tiny $L \otimes_k K$}}
  \put(369,141){\makebox(0,0){\tiny $\GSpec(L)$}}
  \put(257,91){\makebox(0,0){\tiny $\GSpec(K)$}}
  \put(310,91){\makebox(0,0){\scriptsize $X$}}
  \put(369,91){\makebox(0,0){\tiny $\GSpec(\Q_r)$}}
  \put(392,116){\makebox(0,0){\tiny $\Z/3^j$}}
  \put(313,54){\makebox(0,0){\scriptsize $\Hom(H_{\min}, \Z/3^j) = \Hom(\Pi^2, \Z/3^j) = 0$}}
  \put(313,30){\makebox(0,0){\scriptsize $[L:\Q_r] = 3^j > [K:\Q_r] \implies$ no section}}
\end{picture}
\caption{Left: the two-ghost Witt ring $D_{12} = R \times_{\F_2} R$ glued along $\Spec \F_2$ carries a connected non-scalar $S_3$-torsor twisted by the $3$-cycle $c = \Frob_2$, while structural legs still collapse into $\diag(S_3)$. Right: pulling back an unramified $\Z/3^j$-torsor $\GSpec(L) \to \GSpec(\Q_r)$ with $3^j > [K:\Q_r]$ obstructs realizing $\Fin(H_{\min})$ or $\Fin(\Pi^2)$ as the absolute finite-cover category of any Gelfand stack $X$ admitting a finite-degree point $\GSpec(K) \to X$.}
\label{fig:witt-and-gelfand}
\end{figure}

\subsection{Scalar legs, real-norm continuity, and the global gap}

Two further elementary tests separate local/scalar constructions from a global two-leg realization:

\begin{enumerate}
\item \emph{Common scalar legs before descent:} Suppose two lifts $Y \to (S_\infty)_{\et}$ on a connected $Y$ extend the same scalar map from $S = \Spec \Z[1/23]$ (so their composites to $S$ identify their scalar torsors). On each finite stage $U_m$, the two cyclotomic sections differ by a single $g \in C$. For the splitting torsor $P$ of $t^3 - t - 1$, whose restriction to $S_\infty$ has group $A_3$, independent legs must have joint image $A_3^2$ of order $9$, whereas an isomorphism of underlying right $S_3$-torsors forces the joint image into a conjugate diagonal of order at most $3$---contradicting K\"unneth upstairs even after base change to $\C_r$.
\item \emph{Real-norm continuity:} In the norm-parameter model of~\cite[p.~26 and \S 7.3]{Sch26}, consider the positive rational displacements supported away from $23$ given by
\[
  a_j = \frac{23 j + 2}{23 j + 1} \qquad (j \ge 1).
\]
In the real topology $a_j \to 1$, yet $a_j \equiv 2 \pmod{23}$ for every $j \ge 1$. Thus even the first cyclotomic level fails continuity in the real topology of positive rational scales. Likewise, assigning independent local circle monodromies (e.g.\ translation by $1 \bmod 3$ at $p = 2$ and $0$ at all other primes) is compatible with separate local circles while violating the finite reciprocity condition of Proposition~\ref{prop:reciprocity-char}.
\item \emph{Where the global comparison stops:} In~\cite[pp.~33--34, 51--55, \S\S 7.1--7.4, Remark~7.3]{Sch26}, the proposed global internal Gestalt over a base $T$ is carefully distinguished from the fixed-prime setting; in particular, the product $T_\ell = \prod_{p \ne \ell} T_p$ on p.~55 is a parameter base for local objects and supplies no pair of independent global cyclotomic legs with the finite-cover K\"unneth comparison of Proposition~\ref{prop:kunneth-equiv}. Accordingly, Proposition~\ref{prop:gelfand-obstruction} rules out the fixed-prime absolute slice with finite-degree points, while leaving open a genuinely global internal construction with non-scalar legs.
\end{enumerate}


\end{document}